\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,needspace}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,shapes.geometric,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Goluskin's (2016) Bottom Heat-Loss Conjecture Is True: Algebraic Bounds in Internally Heated Convection at All Prandtl Numbers},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\T}{\mathbb{T}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Prn}{\mathrm{Pr}}
\newcommand{\Ek}{\mathrm{Ek}}
\newcommand{\Nu}{\mathrm{Nu}}
\newcommand{\openquestion}[1]{\par\needspace{5\baselineskip}\medskip\noindent\textbf{#1}\par\nopagebreak\smallskip\noindent\ignorespaces}

\title[Goluskin's Bottom Heat-Loss Conjecture]{Goluskin's (2016) Bottom Heat-Loss Conjecture Is True: Algebraic Bounds in Internally Heated Convection at All Prandtl Numbers}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 12, 2026. This version: December 12, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove Goluskin's (2016) Conjecture~2 in full. Between equally cold plates heated uniformly throughout the fluid volume, the bottom heat-loss fraction is at least $1.7306\,R^{-1/3}$ for heat Rayleigh number $R\ge 10^5$, in two and three dimensions, for all positive or infinite Prandtl numbers, with no-slip or stress-free boundaries, uniformly in horizontal periods and rotation, replacing an exponentially small guarantee with a power law free of profile assumptions. For an insulated floor (IH3), its mean temperature is at least $2.3044\,R^{-2/3}$, the first arbitrary-Prandtl algebraic bound toward Goluskin's Conjecture~1 ($R^{-1/3}$). Sharper exponents hold for stress-free plates in 2D or at infinite Prandtl number ($-5/16$, $-5/8$) and at infinite Prandtl number for no-slip floors ($-3/10$, $-3/5$ with arbitrary rotation; $-7/24$, $-7/12$ without rotation on two no-slip plates). We also sharpen rotating and stress-free bulk mean-temperature bounds and extend all full-system estimates to energy solutions; rational and interval arithmetic certify the main prefactors.
\end{abstract}

\section{Introduction}\label{sec:intro}

Internally heated convection governs buoyancy-driven heat transport across planetary mantles, planetary atmospheres, and engineering heat-removal systems. When heat is produced uniformly throughout a horizontal fluid layer, the total rate of escape across the boundaries is fixed by the source, while buoyancy determines how that loss divides between the top and bottom plates. Even when both plates are equally cold, an efficient upward flow carries most heat to the top; a central question is how small the bottom heat-loss fraction can become at large heating rates, and when the floor is insulated, how cold it can become.

In his monograph~\cite[\S1.6.3.4, pp.~17--18]{Goluskin2016}, Goluskin posed two conjectures across all Prandtl numbers: \emph{Conjecture~2} asserts that between equally cold plates (configuration IH1) there exist $c,\alpha>0$ such that the long-time convective heat transport satisfies $\langle wT\rangle\le \tfrac12 - c R^{-\alpha}$---equivalently, the bottom heat-loss fraction $B=\tfrac12-\langle wT\rangle$ obeys $B\ge c R^{-\alpha}$---for all Prandtl numbers and large heat Rayleigh number $R$, while \emph{Conjecture~1} asserts $\langle wT\rangle\le \tfrac12-c R^{-1/3}$ for insulated-bottom configurations IH2 and IH3 (giving $D_0\ge c R^{-1/3}$ on the mean floor temperature in IH3, whereas IH2 has a fixed-flux top and is outside our scope). For years, no lower bound held at arbitrary Prandtl number until Kumar et al.~\cite{Kumar2022} proved exponentially small bounds; power laws were known only at infinite Prandtl number or under an assumed mean-temperature envelope.

Here we prove Goluskin's Conjecture~2 in full, establishing the assumption-free, period-uniform bound $B\ge 1.7306\,R^{-1/3}$ across all Prandtl numbers, dimensions $n\in\{2,3\}$, mechanical boundary conditions, and rotation rates, plus the first arbitrary-Prandtl algebraic bound $D_0\ge 2.3044\,R^{-2/3}$ on the mean floor temperature in IH3. Both follow from one local mechanism: imposing an artificial cold cap above a thin bottom sublayer yields a pointwise lower bound whose energy balance controls convective removal without any ceiling on temperature.

\subsection{Equations and observables}\label{sec:equations}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  >=Stealth,
  font=\footnotesize,
  openfill/.style={fill=black!16, draw=black!58, line width=0.5pt},
  priorred/.style={fill=red!11!white, draw=red!48!black, line width=0.55pt},
  newred/.style={fill=red!52!black!26, postaction={pattern=north east lines, pattern color=red!58!black}, draw=red!52!black, line width=0.90pt},
  thbar/.style={draw=green!40!black, line width=2.2pt},
  thdot/.style={circle, fill=green!40!black, draw=white, line width=0.55pt, minimum size=4.8pt, inner sep=0pt},
  condmark/.style={regular polygon, regular polygon sides=3, draw=black!85, fill=white, inner sep=1.30pt, line width=0.75pt},
  fixmark/.style={rectangle, draw=blue!70!black, fill=white, minimum size=4.3pt, inner sep=0pt, line width=0.75pt},
  submark/.style={circle, draw=red!65!black, fill=white, minimum size=4.5pt, inner sep=0pt, line width=0.80pt},
  dnsmark/.style={diamond, draw=orange!80!black, fill=white, minimum size=5.0pt, inner sep=0pt, line width=0.75pt},
  ihbox/.style={anchor=west, font=\scriptsize, inner sep=1pt}
]

\def\gscale{3.72}
\def\xmax{7.44}
\def\xexpL{7.76}
\def\xexpR{9.36}
\def\xih{9.52}
\def\barh{0.52}

\node[anchor=west, font=\small\bfseries] at (-3.40, 5.62)
  {(A) BEFORE\ \normalfont\footnotesize(Period-uniform bounds $B \ge c R^{-\gamma}$ in IH1; shaded band rules out faster decays)};

\node[font=\scriptsize\bfseries] at (3.72, 5.12) {Decay exponent $\gamma \ge 0$ (smaller $\gamma$ = stronger lower bound)};
\node[font=\scriptsize\bfseries] at (8.56, 5.12) {exp};
\node[anchor=west, font=\scriptsize\bfseries] at (\xih, 5.12) {IH3 exp.\ ($2\gamma$)};

\def\yAone{4.52}
\def\yAtwo{3.76}
\def\yAthr{3.00}
\def\yAfou{2.24}

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yAone)
  {\textbf{Universal}\\[-1pt]\tiny all $\mathrm{Pr}$, any $\Omega$, no-slip/SF};
\filldraw[openfill] (0, \yAone-\barh/2) rectangle (\xmax, \yAone+\barh/2);
\node[font=\scriptsize, text=black!80] at (5.42, \yAone) {\textbf{?}\ Open (no power law)};
\filldraw[openfill] (\xexpL, \yAone-\barh/2) rectangle (\xexpR, \yAone+\barh/2);
\node[submark] at (\xexpL + 0.24, \yAone) {};
\node[anchor=west, font=\tiny, align=left, text=red!60!black, inner sep=0.5pt] at (\xexpL + 0.39, \yAone)
  {\scalebox{0.75}{Kumar '22}\\[-2pt]\scalebox{0.69}{(NS, $\Omega=0$)}};
\node[condmark] at ({(1/3)*\gscale}, \yAone) {};
\node[anchor=west, font=\tiny, text=black!85] at ({(1/3)*\gscale + 0.14}, \yAone) {Chen '24 (profile)};
\node[ihbox, text=black!65] at (\xih, \yAone) {\scalebox{0.90}{exp \tiny(NS, $\Omega=0$)}};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yAtwo)
  {\textbf{Stress-free}\\[-1pt]\tiny 2D all $\mathrm{Pr}$ / 3D $\mathrm{Pr}=\infty$, any $\Omega$};
\filldraw[openfill] (0, \yAtwo-\barh/2) rectangle (\xmax, \yAtwo+\barh/2);
\filldraw[openfill] (\xexpL, \yAtwo-\barh/2) rectangle (\xexpR, \yAtwo+\barh/2);
\node[font=\scriptsize, text=black!80] at (0.86, \yAtwo) {\textbf{?}\ Open};
\node[fixmark] at ({0.5*\gscale}, \yAtwo) {};
\node[anchor=west, font=\tiny, text=blue!70!black] at ({0.5*\gscale + 0.12}, \yAtwo) {Anon.\ '26~\protect\cite{AnonZenodo2026} (fixed)};
\node[submark] at ({(40/29)*\gscale}, \yAtwo) {};
\node[anchor=west, font=\tiny, text=red!60!black, align=left] at ({(40/29)*\gscale + 0.09}, \yAtwo)
  {\scalebox{0.73}{Arslan--Rojas '25}\\[-2pt]\scalebox{0.68}{$40/29$ ($\mathrm{Pr}=\infty,\Omega=0$)}};
\node[ihbox, text=black!55] at (\xih, \yAtwo) {---};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yAthr)
  {\textbf{Rigid bottom}\\[-1pt]\tiny top rigid/SF, $\mathrm{Pr}=\infty$, any $\Omega$};
\filldraw[openfill] (0, \yAthr-\barh/2) rectangle (\xmax, \yAthr+\barh/2);
\filldraw[openfill] (\xexpL, \yAthr-\barh/2) rectangle (\xexpR, \yAthr+\barh/2);
\node[font=\scriptsize, text=black!80] at (1.20, \yAthr) {\textbf{?}\ Open};
\node[submark] at ({(2/3)*\gscale}, \yAthr) {};
\node[anchor=west, font=\tiny, text=red!60!black] at ({(2/3)*\gscale + 0.14}, \yAthr)
  {Arslan '24: $2/3$ ($\mathrm{Ek}$-dependent)};
\node[ihbox, text=black!55] at (\xih, \yAthr) {---};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yAfou)
  {\textbf{Rigid, nonrot.}\\[-1pt]\tiny both plates, $\mathrm{Pr}=\infty$, $\Omega=0$};
\filldraw[openfill] (0, \yAfou-\barh/2) rectangle ({(2/3)*\gscale}, \yAfou+\barh/2);
\filldraw[priorred] ({(2/3)*\gscale}, \yAfou-\barh/2) rectangle (\xmax, \yAfou+\barh/2);
\filldraw[priorred] (\xexpL, \yAfou-\barh/2) rectangle (\xexpR, \yAfou+\barh/2);
\node[font=\scriptsize, text=black!80] at (0.62, \yAfou) {\textbf{?}};
\node[font=\scriptsize, text=black!80] at (1.88, \yAfou) {\textbf{?}};
\node[font=\tiny] at (4.96, \yAfou) {Arslan--Rojas '25: $2/3$ \ (Arslan '23: $2$)};
\node[fixmark] at ({(1/3)*\gscale}, \yAfou) {};
\node[ihbox, text=black!65] at (\xih, \yAfou) {$4$ \tiny(Arslan '23)};

\foreach \yy in {\yAone, \yAtwo, \yAthr, \yAfou} {
  \node[font=\tiny, text=black!65] at (7.60, \yy) {//};
}

\node[anchor=west, font=\small\bfseries] at (-3.40, 1.36)
  {(B) AFTER\ \normalfont\footnotesize(Theorem~\protect\ref{thm:bottom}: Goluskin's Conjecture~2 proved; faster decays ruled out)};

\def\yBone{0.70}
\def\yBtwo{-0.06}
\def\yBthr{-0.82}
\def\yBfou{-1.58}

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yBone)
  {\textbf{Universal}\\[-1pt]\tiny all $\mathrm{Pr}$, any $\Omega$, no-slip/SF};
\filldraw[openfill] (0, \yBone-\barh/2) rectangle ({(1/3)*\gscale}, \yBone+\barh/2);
\filldraw[newred] ({(1/3)*\gscale}, \yBone-\barh/2) rectangle (\xmax, \yBone+\barh/2);
\filldraw[newred] (\xexpL, \yBone-\barh/2) rectangle (\xexpR, \yBone+\barh/2);
\draw[thbar] ({(1/3)*\gscale}, \yBone-\barh/2) -- ({(1/3)*\gscale}, \yBone+\barh/2);
\node[thdot] at ({(1/3)*\gscale}, \yBone) {};
\node[font=\scriptsize, text=black!80] at (0.61, \yBone) {\textbf{?}};
\node[fill=white, fill opacity=0.93, text opacity=1, inner sep=1.2pt, font=\scriptsize\bfseries, text=green!34!black]
  at (4.55, \yBone) {NEW $\gamma=1/3$ ($1.7306\,R^{-1/3}$, all $\mathrm{Pr}$)};
\node[condmark] at ({(1/3)*\gscale + 0.19}, \yBone) {};
\node[submark] at (\xexpL + 0.24, \yBone) {};
\node[ihbox, font=\scriptsize\bfseries, text=green!34!black] at (\xih, \yBone) {NEW $2/3$};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yBtwo)
  {\textbf{Stress-free}\\[-1pt]\tiny 2D all $\mathrm{Pr}$ / 3D $\mathrm{Pr}=\infty$, any $\Omega$};
\filldraw[openfill] (0, \yBtwo-\barh/2) rectangle ({(5/16)*\gscale}, \yBtwo+\barh/2);
\filldraw[newred] ({(5/16)*\gscale}, \yBtwo-\barh/2) rectangle (\xmax, \yBtwo+\barh/2);
\filldraw[newred] (\xexpL, \yBtwo-\barh/2) rectangle (\xexpR, \yBtwo+\barh/2);
\draw[thbar] ({(5/16)*\gscale}, \yBtwo-\barh/2) -- ({(5/16)*\gscale}, \yBtwo+\barh/2);
\node[thdot] at ({(5/16)*\gscale}, \yBtwo) {};
\node[font=\scriptsize, text=black!80] at (0.57, \yBtwo) {\textbf{?}};
\node[fill=white, fill opacity=0.93, text opacity=1, inner sep=1.0pt, font=\scriptsize\bfseries, text=green!34!black]
  at (3.50, \yBtwo) {\scalebox{0.76}{NEW $5/16$ ($2.0316\,R^{-5/16}$)}};
\node[fixmark] at ({0.5*\gscale}, \yBtwo) {};
\node[submark] at ({(40/29)*\gscale}, \yBtwo) {};
\node[ihbox, font=\scriptsize\bfseries, text=green!34!black] at (\xih, \yBtwo) {NEW $5/8$};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yBthr)
  {\textbf{Rigid bottom}\\[-1pt]\tiny top rigid/SF, $\mathrm{Pr}=\infty$, any $\Omega$};
\filldraw[openfill] (0, \yBthr-\barh/2) rectangle ({0.3*\gscale}, \yBthr+\barh/2);
\filldraw[newred] ({0.3*\gscale}, \yBthr-\barh/2) rectangle (\xmax, \yBthr+\barh/2);
\filldraw[newred] (\xexpL, \yBthr-\barh/2) rectangle (\xexpR, \yBthr+\barh/2);
\draw[thbar] ({0.3*\gscale}, \yBthr-\barh/2) -- ({0.3*\gscale}, \yBthr+\barh/2);
\node[thdot] at ({0.3*\gscale}, \yBthr) {};
\node[font=\scriptsize, text=black!80] at (0.54, \yBthr) {\textbf{?}};
\node[anchor=west, fill=white, fill opacity=0.93, text opacity=1, inner sep=1.0pt, font=\scriptsize\bfseries, text=green!34!black]
  at (2.74, \yBthr) {\scalebox{0.74}{NEW $3/10$ ($1.6518\,R^{-3/10}$, uniform in $\Omega$)}};
\node[submark] at ({(2/3)*\gscale}, \yBthr) {};
\node[ihbox, font=\scriptsize\bfseries, text=green!34!black] at (\xih, \yBthr) {NEW $3/5$};

\node[anchor=east, align=right, font=\scriptsize] at (-0.18, \yBfou)
  {\textbf{Rigid, nonrot.}\\[-1pt]\tiny both plates, $\mathrm{Pr}=\infty$, $\Omega=0$};
\filldraw[openfill] (0, \yBfou-\barh/2) rectangle ({(7/24)*\gscale}, \yBfou+\barh/2);
\filldraw[newred] ({(7/24)*\gscale}, \yBfou-\barh/2) rectangle ({(2/3)*\gscale}, \yBfou+\barh/2);
\filldraw[priorred] ({(2/3)*\gscale}, \yBfou-\barh/2) rectangle (\xmax, \yBfou+\barh/2);
\filldraw[priorred] (\xexpL, \yBfou-\barh/2) rectangle (\xexpR, \yBfou+\barh/2);
\draw[thbar] ({(7/24)*\gscale}, \yBfou-\barh/2) -- ({(7/24)*\gscale}, \yBfou+\barh/2);
\node[thdot] at ({(7/24)*\gscale}, \yBfou) {};
\node[font=\scriptsize, text=black!80] at (0.54, \yBfou) {\textbf{?}};
\node[anchor=west, fill=white, fill opacity=0.93, text opacity=1, inner sep=0.7pt, font=\tiny\bfseries, text=green!34!black]
  at (1.42, \yBfou) {\scalebox{0.72}{NEW $7/24$}};
\node[font=\tiny, text=black!70] at (4.96, \yBfou) {Prior $2/3$ (prev.\ $2$)};
\node[fixmark] at ({(1/3)*\gscale}, \yBfou) {};
\node[ihbox, font=\scriptsize\bfseries, text=green!34!black] at (\xih, \yBfou) {NEW $7/12$};

\foreach \yy in {\yBone, \yBtwo, \yBthr, \yBfou} {
  \node[font=\tiny, text=black!65] at (7.60, \yy) {//};
}

\draw[densely dashed, black!65, line width=0.6pt] (0, \yAfou-\barh/2-0.08) -- (0, \yAone+\barh/2+0.12);
\draw[densely dashed, black!65, line width=0.6pt] (0, \yBfou-\barh/2-0.12) -- (0, \yBone+\barh/2+0.12);

\draw[->, line width=0.65pt] (0, -2.08) -- (\xmax + 0.14, -2.08);
\foreach \val/\lbl in {0/$0$, 0.3333/$\tfrac13$, 0.6667/$\tfrac23$, 1.0/$1$, 1.3793/$\tfrac{40}{29}$, 2.0/$2$} {
  \draw[line width=0.6pt] ({\val*\gscale}, -2.08) -- ({\val*\gscale}, -2.17);
  \node[anchor=north, font=\scriptsize] at ({\val*\gscale}, -2.20) {\lbl};
}
\draw[line width=0.65pt] (\xexpL, -2.08) -- (\xexpR, -2.08);
\node[anchor=north, font=\scriptsize] at (8.56, -2.20) {$\infty$ (exp)};

\node[dnsmark] at ({0.092*\gscale}, -2.08) {};
\draw[<-, orange!75!black, line width=0.55pt] ({0.092*\gscale}, -2.20) -- ({0.092*\gscale}, -2.72) -- (-0.06, -2.72);
\node[anchor=east, font=\tiny, text=orange!70!black] at (-0.11, -2.72)
  {\scalebox{0.88}{2D DNS $0.092$ ($\mathrm{Pr}=10^3$, not a bound)}};

\begin{scope}[yshift=-3.24cm, xshift=-3.35cm]
  \filldraw[priorred] (0, 0) rectangle (0.38, 0.22);
  \node[anchor=west, font=\scriptsize] at (0.46, 0.11) {Ruled out (prior)};

  \filldraw[newred] (3.00, 0) rectangle (3.38, 0.22);
  \node[anchor=west, font=\scriptsize\bfseries, text=red!52!black] at (3.46, 0.11) {NEW ruled out (Thm.~\protect\ref{thm:bottom})};

  \filldraw[openfill] (7.65, 0) rectangle (8.03, 0.22);
  \node[anchor=west, font=\scriptsize] at (8.11, 0.11) {Open gap (Question~8.1)};

  \draw[thbar] (11.75, -0.02) -- (11.75, 0.24);
  \node[thdot] at (11.75, 0.11) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!34!black] at (11.92, 0.11) {NEW threshold};
\end{scope}

\begin{scope}[yshift=-3.66cm, xshift=-3.35cm]
  \node[condmark] at (0.19, 0.11) {};
  \node[anchor=west, font=\scriptsize] at (0.43, 0.11) {Chen '24 (profile)};

  \node[fixmark] at (3.15, 0.11) {};
  \node[anchor=west, font=\scriptsize] at (3.39, 0.11) {Anon.\ '26~\protect\cite{AnonZenodo2026} (fixed)};

  \node[submark] at (6.45, 0.11) {};
  \node[anchor=west, font=\scriptsize] at (6.69, 0.11) {Sub-regime ($\mathrm{NS}$ / $\Omega=0$ / $\mathrm{Ek}$-dep.)};

  \node[dnsmark] at (12.15, 0.11) {};
  \node[anchor=west, font=\scriptsize] at (12.37, 0.11) {2D DNS ($\mathrm{Pr}=10^3$)};
\end{scope}

\end{tikzpicture}
\caption{Before and after for assumption-free, period-uniform lower bounds on bottom heat loss $B\ge c R^{-\gamma}$ (IH1) and insulated-floor temperature $D_0\ge c R^{-2\gamma}$ (IH3) across the four regimes of Theorem~\ref{thm:bottom}.}
\label{fig:overview}
\end{figure}

Let $\D=\T^{n-1}\times(0,1)$, where $n\in\{2,3\}$ and the horizontal periods are arbitrary and finite. In thermal diffusion units, the velocity $u=(u_h,w)$, pressure $p$, and temperature $T$ satisfy the Boussinesq equations
\begin{equation}\label{eq:boussinesq}
\begin{aligned}
 T_t+u\cdot\nabla T &=\Delta T+1,\qquad \nabla\cdot u=0,\\
 \Prn^{-1}(u_t+u\cdot\nabla u)+\Omega e_z\times u
   &=-\nabla p+\Delta u+RT e_z.
\end{aligned}
\end{equation}
Here $R>0$ is the heat Rayleigh number built from the unit volumetric source, $\Prn>0$ is the Prandtl number (the ratio of kinematic viscosity to thermal diffusivity), and $\Omega=\Ek^{-1}\ge 0$ is the inverse Ekman number. When $\Prn=\infty$, the inertial term $\Prn^{-1}(u_t+u\cdot\nabla u)$ is omitted. In the planar two-component system ($n=2$) we take $\Omega=0$; all assertions uniform in rotation concern the three-dimensional system ($n=3$).

Both horizontal plates $z=0$ and $z=1$ are impermeable ($w=0$). On each plate we impose either the no-slip (rigid) condition $u_h=0$ or the stress-free condition $\partial_z u_h=0$. The top plate is kept cold, $T|_{z=1}=0$. Following Goluskin~\cite{Goluskin2016}, we denote by \emph{IH1} the isothermal bottom condition $T|_{z=0}=0$ and by \emph{IH3} the insulated bottom condition $T_z|_{z=0}=0$. The fixed-flux top configuration IH2 is outside the scope of this paper.

Write $\overline{f}(z,t)$ for the horizontal average of a field $f$ at height $z$ and time $t$, $[f]_\tau=\tau^{-1}\int_0^\tau f(t)\,dt$ for the time average on $[0,\tau]$, and $\langle f\rangle_\tau=[\int_0^1 \overline{f}\,dz]_\tau$ for the combined space--time average. Spatial integrals and $L^2$ norms always use unit horizontal measure, and sublayer integrals over $(0,\delta)$ are not divided by $\delta$ unless stated explicitly. Define
\begin{equation}\label{eq:obs}
 Q_*=\limsup_{\tau\to\infty}\langle wT\rangle_\tau,\qquad
 \Theta_*=\liminf_{\tau\to\infty}\langle T\rangle_\tau.
\end{equation}
In IH1, the long-time outward bottom heat-loss fraction is
\[
 B=\tfrac12-Q_*,
\]
which equals $\liminf_{\tau\to\infty}[\overline{T_z}(0)]_\tau$ for regular solutions. In IH3, the bottom heat flux vanishes identically and the response is the long-time mean floor temperature
\[
 D_0=\liminf_{\tau\to\infty}[\overline{T}(0)]_\tau=\tfrac12-Q_*,
\]
or equivalently the Nusselt number $\Nu=1/(2D_0)$, defined as the ratio of the conductive bottom temperature $C(0)=1/2$ to the convective floor temperature $D_0$~\cite[Eq.~(1.32)]{Goluskin2016}. These identities follow from the vertical flux balance in Section~\ref{sec:prelim}; no existence of a limiting time average is assumed.

\subsection{Relation to earlier bounds}\label{sec:literature}

Lower bounds on the bulk mean temperature $\Theta_*$ and lower bounds on the bottom response $B$ or $D_0$ address distinct mechanisms. For instance, Lu, Doering, and Busse~\cite{LuDoeringBusse2004} proved $\Theta_*\gtrsim R^{-1/3}$ in IH1, and Whitehead and Doering~\cite{WhiteheadDoering2011} improved the no-slip infinite-Prandtl mean-temperature bound to order $(R\log R)^{-1/4}$; neither estimate by itself prevents the bottom heat-loss fraction $B$ from vanishing exponentially fast.

The uniform-heating bounds compared in Table~\ref{tab:comparison} are expressed in the unit-source thermal-diffusion nondimensionalization $R = g\alpha_T H_{\mathrm{vol}} d^5/(\rho_{\mathrm{f}} c_p\nu\kappa^2)$ and Ekman convention $\Ek = \Omega^{-1} = \nu/(2\Omega_{\mathrm{rot}}d^2)$ (so the reduced Rayleigh number $\rho = R\Ek^{4/3}$ introduced in Section~\ref{sec:rotating} coincides with $\mathcal{R}$ in~\cite{Zhang2026}), with raw mean temperature normalized so that the static conductive mean equals $1/12$ in IH1 and $1/3$ in IH3. Figures~\ref{fig:overview}--\ref{fig:quantitative} and Table~\ref{tab:comparison} summarize how our main results (Theorems~\ref{thm:bottom}, \ref{thm:rotating}, and~\ref{thm:sf-mean}) compare with earlier rigorous bounds; all implied constants in order estimates are strictly positive and independent of $R$ in the stated regimes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]

\begin{axis}[
  name=panelA,
  width=7.10cm, height=5.25cm,
  xmode=log, ymode=log,
  xmin=5.0, xmax=1000,
  ymin=0.0025, ymax=0.145,
  xlabel={$\rho = R\,\mathrm{Ek}^{4/3}$},
  ylabel={Mean temp.\ bound $\Theta_*$},
  title style={font=\footnotesize\bfseries, yshift=2pt},
  title={(a) Rotating SF IH1 (Thm.~\protect\ref{thm:rotating} vs.\ Zhang '26)},
  grid=major,
  grid style={black!10},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  legend style={
    at={(0.5,-0.27)}, anchor=north,
    font=\tiny, fill=white,
    draw=black!35, inner sep=1.8pt, cells={anchor=west}
  }
]
  \addplot[draw=none, fill=red!13, postaction={pattern=north east lines, pattern color=red!45!black}, forget plot]
    coordinates {(5, 0.083333) (1000, 0.083333) (1000, 0.145) (5, 0.145)} \closedcycle;

  \addplot[draw=none, fill=black!9, forget plot]
    coordinates {(5, 0.0025) (1000, 0.0025) (1000, 0.083333) (5, 0.083333)} \closedcycle;

  \addplot[draw=none, fill=green!50!black!26, postaction={pattern=north west lines, pattern color=green!35!black}, domain=14.33:1000, samples=90, forget plot]
    {0.83697*x^(-0.75) - 2.73646*x^(-1.5)} |- (axis cs:14.33,0.0025) -- cycle;

  \addplot[draw=none, fill=red!14, postaction={pattern=north east lines, pattern color=red!48!black}, forget plot]
    coordinates {(5.0, 0.083333) (5.824, 0.083333) (5.824, 0.0025) (5.0, 0.0025)} \closedcycle;
  \addplot[draw=none, fill=red!14, postaction={pattern=north east lines, pattern color=red!48!black}, domain=5.824:19.18, samples=45, forget plot]
    {1.132*x^(-6/7) - 1.606*x^(-9/7)} |- (axis cs:5.824,0.0025) -- cycle;
  \addplot[draw=none, fill=red!14, postaction={pattern=north east lines, pattern color=red!48!black}, domain=19.18:1000, samples=75, forget plot]
    {0.6599*x^(-0.75) - 1.512*x^(-1.5)} |- (axis cs:19.18,0.0025) -- cycle;

  \addplot[densely dashed, black!75, line width=0.8pt, domain=5:1000, samples=2] {1/12};
  \addlegendentry{Conduction $\Theta_* = 1/12$}

  \addplot[solid, green!38!black, line width=1.45pt, domain=9.081:1000, samples=100]
    {0.83697*x^(-0.75) - 2.73646*x^(-1.5)};
  \addlegendentry{Thm.~\protect\ref{thm:rotating} (full+NH-QG, $\rho\ge 9.081$)}

  \addplot[dashed, red!65!black, line width=1.15pt, domain=5.824:19.18, samples=45]
    {1.132*x^(-6/7) - 1.606*x^(-9/7)};
  \addlegendentry{Zhang '26 (NH-QG only)}
  \addplot[dashed, red!65!black, line width=1.15pt, domain=19.18:1000, samples=80, forget plot]
    {0.6599*x^(-0.75) - 1.512*x^(-1.5)};

  \addplot[only marks, mark=*, mark size=2.1pt, green!38!black, forget plot]
    coordinates {(9.081, 0.05999)};
  \addplot[only marks, mark=square*, mark size=2.1pt, red!65!black, forget plot]
    coordinates {(19.18, 0.05401)};

  \draw[dotted, black!70, line width=0.75pt] (axis cs:5.824, 0.0025) -- (axis cs:5.824, 0.083333);
  \node[anchor=east, font=\tiny, text=black!90, rotate=90, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.0pt]
    at (axis cs:6.65, 0.042) {\scalebox{0.80}{NH-QG $\rho\!\le\!5.824$}};

  \node[font=\tiny\bfseries, text=red!60!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.4pt]
    at (axis cs:80, 0.112) {Impossible ($\Theta_* > 1/12$)};
  \node[font=\tiny, text=black!80] at (axis cs:215, 0.056) {Open / allowed};
  \node[font=\tiny\bfseries, text=green!30!black, align=center, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.5pt, draw=green!35!black!45]
    (newgain) at (axis cs:420, 0.029) {NEW gain\\[-1pt]($\rho\!\ge\!14.33$)};
  \draw[->, >=Stealth, green!30!black, line width=0.80pt]
    (newgain.south west) -- (axis cs:145, 0.0166);
\end{axis}

\begin{axis}[
  name=panelB,
  at={(panelA.east)}, anchor=west, xshift=1.80cm,
  width=7.10cm, height=5.25cm,
  xmode=log, ymode=log,
  xmin=7e4, xmax=4.2e8,
  ymin=3.5e-4, ymax=0.115,
  xlabel={Heat Rayleigh number $R$},
  ylabel={Bottom heat $B$ (IH1)},
  title style={font=\footnotesize\bfseries, yshift=2pt},
  title={(b) IH1 bounds vs.\ prior formula~\protect\eqref{eq:zenodo-func}},
  grid=major,
  grid style={black!10},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  legend style={
    at={(0.5,-0.27)}, anchor=north,
    legend columns=2,
    /tikz/every even column/.append style={column sep=7pt},
    font=\tiny, fill=white,
    draw=black!35, inner sep=2.0pt, cells={anchor=west},
    legend image post style={scale=0.72}
  }
]
  \addplot[solid, green!38!black, line width=1.45pt, mark=*, mark size=2.1pt]
    coordinates {(1e5, 0.055636) (1e6, 0.027093) (1e7, 0.013193) (1e8, 0.006424)};
  \addlegendentry{Thm.~\protect\ref{thm:bottom} SF ($\beta=1$)}

  \addplot[dash dot, blue!65!black, line width=1.25pt, mark=triangle*, mark size=2.4pt, mark options={solid}]
    coordinates {(1e5, 0.049417) (1e6, 0.025247) (1e7, 0.012898) (1e8, 0.006589)};
  \addlegendentry{Thm.~\protect\ref{thm:bottom} NS ($\beta=2$)}

  \addplot[dash pattern=on 6pt off 2.2pt on 1.2pt off 2.2pt on 1.2pt off 2.2pt, violet!70!black, line width=1.20pt, mark=o, mark size=2.55pt, mark options={solid, fill=white, line width=0.95pt}]
    coordinates {(1e5, 0.037285) (1e6, 0.017306) (1e7, 0.008033) (1e8, 0.003728)};
  \addlegendentry{Thm.~\protect\ref{thm:bottom} Univ.}

  \addplot[dashed, red!65!black, line width=1.10pt, mark=square, mark size=2.1pt, mark options={solid, fill=white}]
    coordinates {(1e5, 0.032801) (1e6, 0.014909) (1e7, 0.006867) (1e8, 0.003183)};
  \addlegendentry{\protect\eqref{eq:zenodo-func} upper, NS}

  \addplot[dotted, red!65!black, line width=1.20pt, mark=diamond, mark size=2.4pt, mark options={solid, fill=white}]
    coordinates {(1e5, 0.016265) (1e6, 0.005108) (1e7, 0.001620) (1e8, 0.000517)};
  \addlegendentry{\protect\eqref{eq:zenodo-func} upper, SF}

  \draw[green!35!black, line width=0.55pt] (axis cs:1.25e8, 0.006424) -- (axis cs:2.45e8, 0.006424);
  \draw[green!35!black, line width=0.55pt] (axis cs:1.25e8, 0.000517) -- (axis cs:2.45e8, 0.000517);
  \draw[<->, >=Stealth, green!35!black, line width=0.85pt] (axis cs:2.15e8, 0.00055) -- (axis cs:2.15e8, 0.00615);
  \node[anchor=east, font=\tiny\bfseries, text=green!30!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.2pt]
    at (axis cs:1.80e8, 0.00175) {$12.4\times$ SF};

  \node[anchor=north east, font=\tiny, text=red!60!black, align=right, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.5pt]
    at (axis cs:3.6e8, 0.102) {Square/diamond curves: upper\\[-1pt]enclosures of \protect\eqref{eq:zenodo-func}, not $B$};
\end{axis}

\end{tikzpicture}
\caption{Quantitative upgrades: (a)~rotating stress-free mean-temperature bound (Theorem~\ref{thm:rotating}) versus the three-regime NH-QG bound of Zhang et al.~\cite{Zhang2026}; (b)~IH1 bottom heat-loss lower bounds (Theorem~\ref{thm:bottom}) versus upper enclosures of the earlier fixed-period bound~\eqref{eq:zenodo-func} of~\cite{AnonZenodo2026}.}
\label{fig:quantitative}
\end{figure}

\begin{table}[t!]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.39\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} @{}}
\toprule
Observable and regime & Earlier rigorous result & Result in this paper \\
\midrule
IH1 ($B$) and IH3 ($D_0$), no slip, arbitrary $\Prn$ &
Kumar et al.~\cite{Kumar2022} proved $R^{1/5}e^{-cR^{3/5}}$ and $R^{-1/5}e^{-c'R^{3/5}}$, building on the finite-$R$ work of Arslan et al.~\cite{Arslan2021}. &
$1.7306\,R^{-1/3}$ for $B$ and $2.3044\,R^{-2/3}$ for $D_0$ ($R\ge 10^5$), also stress-free and rotating (Theorem~\ref{thm:bottom}). \\
\addlinespace[3pt]
IH1 ($B$), no slip, finite $\Prn$ &
Chen et al.~\cite[Eqs.~(14), (21)--(22)]{Chen2024} imply $B\gtrsim R^{-1/3}$ under a triangular upper-envelope hypothesis on $\overline{T}$. &
Assumption-free $B\ge 1.7306\,R^{-1/3}$ at all $\Prn$ with no profile hypothesis (Theorem~\ref{thm:bottom}). \\
\addlinespace[3pt]
IH1 ($B$) and IH3 ($D_0$), no slip, $\Prn=\infty$, $\Omega=0$ &
Arslan et al.~\cite{Arslan2023} obtained $R^{-2}$ and $R^{-4}$. &
$1.4197\,R^{-7/24}$ and $2.1630\,R^{-7/12}$ without rotation (Theorem~\ref{thm:bottom}). \\
\addlinespace[3pt]
IH1 ($B$), $\Prn=\infty$, $\Omega=0$ &
Arslan and Rojas~\cite{ArslanRojas2025} gave leading powers $R^{-2/3}$ (no slip) and $R^{-40/29}$ (stress-free) with logarithmic factors. An unrefereed Oct.\ 2026 preprint~\cite{AnonZenodo2026} gives $(R\log R)^{-1/3}$ and $R^{-1/2}$ at fixed periods. &
$1.4197\,R^{-7/24}$ (no slip) and $2.0316\,R^{-5/16}$ (stress-free, also 2D all $\Prn$ and 3D rotating $\Prn=\infty$, plus $D_0\ge 3.9049\,R^{-5/8}$), uniformly in periods (Theorem~\ref{thm:bottom}). \\
\addlinespace[3pt]
IH1 ($B$), rotating, no slip, $\Prn=\infty$ &
Arslan~\cite[Table~1]{Arslan2024} gave regime-dependent bounds including $R^{-2/3}$, $R^{-1}$, and $(\Ek/R)^{2/3}$ plus a conductive regime. &
$1.6518\,R^{-3/10}$ uniformly in rotation (and $D_0\ge 2.8138\,R^{-3/5}$, top rigid or SF); exact conduction bounds stay stronger where applicable (Theorem~\ref{thm:bottom}). \\
\addlinespace[3pt]
IH1 ($\Theta_*$), stress-free, 2D all $\Prn$ or 3D $\Prn=\infty$ &
Whitehead and Doering~\cite{WhiteheadDoering2012} gave $0.8473\,R^{-5/17}$ (2D, $\Omega=0$) and $0.6910\,R^{-5/17}$ (3D $\Prn=\infty$, $\Omega=0$). &
$1.1855\,R^{-5/17}$ for large $R$ (any $\Omega\ge 0$ in 3D $\Prn=\infty$; Table~\ref{tab:sf-mean}, Theorem~\ref{thm:sf-mean}). \\
\addlinespace[3pt]
IH3 ($\Theta_*$), stress-free, 2D all $\Prn$ or 3D $\Prn=\infty$ &
Goluskin~\cite[Eq.~(2.50)]{Goluskin2016} gave a general asymptotic lower bound $\approx 1.62\,R^{-1/3}$ (all $\Prn$, any BC). &
$1.6975\,R^{-5/17}$ for large $R$ (any $\Omega\ge 0$ in 3D $\Prn=\infty$; Table~\ref{tab:sf-mean}, Theorem~\ref{thm:sf-mean}). \\
\addlinespace[3pt]
Rapidly rotating IH1 ($\Theta_*$), stress-free, $\Prn=\infty$ &
Zhang et al.~\cite[Thm.~1]{Zhang2026} proved three non-hydrostatic quasigeostrophic (NH-QG) branches: conduction ($\rho\le 5.824$), $1.132\rho^{-6/7}-1.606\rho^{-9/7}$ ($5.824\le\rho<19.18$), and $0.6599\rho^{-3/4}-1.512\rho^{-3/2}$ ($\rho\ge 19.18$). &
$0.83697\,\rho^{-3/4}-2.73646\,\rho^{-3/2}$ ($\rho\ge 9.081$) in both full and NH-QG systems (beating the full NH-QG bound for $\rho\ge 14.33$), plus full-system $B,D_0$ bounds (Theorem~\ref{thm:rotating}). \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Comparison of rigorous lower bounds in internally heated convection, expressed in the heat Rayleigh number $R$ of~\eqref{eq:boussinesq}.}
\label{tab:comparison}
\end{table}

Our weighted velocity estimate near a stress-free boundary in Section~\ref{sec:stress-free} is related in spirit to the weighted velocity estimate of Ding et al.~\cite{Ding2026} for Rayleigh--B\'enard convection. Here a quadratic vorticity balance suffices; unlike Rayleigh--B\'enard convection, the uniform internal heat source prevents a direct use of a boundary-temperature maximum principle. We return to this distinction and the resulting open problems in Section~\ref{sec:discussion}.

\section{Global balances and bottom bounds}\label{sec:bottom}

We first present the arguments for global solutions that are smooth up to the boundaries after a finite time; Section~\ref{sec:energy} establishes the precise weak formulation and extends every estimate to energy solutions. In the classical setting, shifting to a sufficiently late starting time allows us to assume $T\ge 0$. Indeed, from any regular time at which $T\ge -M$, the spatially constant function $s-M$ at elapsed time $s\in[0,M]$ is a subsolution of the heat equation in~\eqref{eq:boussinesq} that satisfies the insulating condition and is nonpositive at any cold plate; scalar comparison therefore yields $T\ge 0$ after elapsed time $M$ and for all subsequent times.

\subsection{Preliminary balances}\label{sec:prelim}

The static conductive temperature profile $C(z)$ solves $-C''=1$ with the thermal boundary conditions of the problem. Setting $m=12$ in IH1 and $m=3$ in IH3, we have
\begin{equation}\label{eq:conductive}
 C(z)=
 \begin{cases}
  z(1-z)/2 & \text{in IH1},\\
  (1-z^2)/2 & \text{in IH3},
 \end{cases}
 \qquad \int_0^1 C(z)\,dz=\int_0^1 C'(z)^2\,dz=\frac1m.
\end{equation}
Denote the initial data by $T_{\mathrm{in}}$ and $u_{\mathrm{in}}$. Integration by parts yields $\int_0^1 \overline{T}\,dz=\int_0^1 C'\overline{T_z}\,dz$. Testing the heat and momentum equations in~\eqref{eq:boussinesq} by $T$ and $u$, respectively, produces the finite-time energy inequalities
\begin{equation}\label{eq:energy}
\begin{aligned}
 \tfrac12\|T(\tau)\|_2^2+\tau\langle|\nabla T|^2\rangle_\tau
 &\le \tfrac12\|T_{\mathrm{in}}\|_2^2+\tau\langle T\rangle_\tau,\\
 \langle|\nabla u|^2\rangle_\tau
 &\le R\langle wT\rangle_\tau+\frac{\|u_{\mathrm{in}}\|_2^2}{2\Prn\,\tau},
\end{aligned}
\end{equation}
where the inertial initial-data term is absent when $\Prn=\infty$, and the Coriolis force does no work. Applying vertical Poincar\'e and Young's inequality in~\eqref{eq:energy} bounds $\langle|\nabla T|^2\rangle_\tau$ and implies $\|T(\tau)\|_2=O(\sqrt{1+\tau})$. Combining vertical Poincar\'e and Cauchy--Schwarz bounds $\langle wT\rangle_\tau$ by a constant multiple of $\langle|\nabla u|^2\rangle_\tau^{1/2}$ for $\tau\ge 1$, which yields a preliminary finite bound on the time-averaged kinetic dissipation.

The time-averaged upward heat flux $J_\tau(z)=[\overline{wT}-\partial_z\overline{T}]_\tau$ satisfies
\begin{equation}\label{eq:flux}
 J_\tau'(z)=1-\frac{\overline{T}(z,\tau)-\overline{T}(z,0)}{\tau}.
\end{equation}
The vertical primitive of the endpoint term is uniformly $o(1)$ in $z\in[0,1]$ as $\tau\to\infty$. In IH1, $J_\tau(0)=-[\overline{T_z}(0)]_\tau$ and $\int_0^1 J_\tau\,dz=\langle wT\rangle_\tau$; in IH3, $J_\tau(0)=0$ and $\int_0^1 J_\tau\,dz=\langle wT\rangle_\tau+[\overline{T}(0)]_\tau$. Integrating~\eqref{eq:flux} twice therefore proves the identities for $B$ and $D_0$ stated in Section~\ref{sec:equations}. Nonnegativity of $T$ implies $[\overline{T_z}(0)]_\tau\ge 0$ in IH1 and $[\overline{T}(0)]_\tau\ge 0$ in IH3.

Throughout the proofs we pass to a sequence of horizons $\tau\to\infty$ realizing the desired $\limsup$ or $\liminf$, and extract further subsequences along which all bounded scalar averages converge. Along such a sequence, write $Q,\Theta,E,H$ for the limits of $\langle wT\rangle_\tau$, $\langle T\rangle_\tau$, $\langle|\nabla u|^2\rangle_\tau$, and $\langle|\nabla_h T|^2\rangle_\tau$, respectively. In the bottom estimates we choose $Q=Q_*$; in the mean-temperature estimates we choose $\Theta=\Theta_*$ and retain the associated $Q$, which may differ from $Q_*$. Since $\int_0^1\overline{T_z}^2\,dz\ge m(\int_0^1\overline{T}\,dz)^2$ by Cauchy--Schwarz against $C'$, we have
\begin{equation}\label{eq:global-bounds}
 0\le Q\le\tfrac12,\qquad
 E\le RQ\le E_0:=\frac{R}{2},\qquad
 0\le\Theta\le\frac1m,\qquad
 H\le\Theta-m\Theta^2\le H_0:=\frac{1}{4m}.
\end{equation}

\subsection{Bottom heat loss and bottom temperature}\label{sec:thm1}

Set $Y=B$ and $\sigma=1$ in IH1 ($m=12$), and set $Y=D_0$ and $\sigma=2$ in IH3 ($m=3$).

\begin{theorem}[Bottom heat loss and bottom temperature]\label{thm:bottom}
Let $Y=B$ and $\sigma=1$ in IH1 ($m=12$), and let $Y=D_0$ and $\sigma=2$ in IH3 ($m=3$). Suppose that along the chosen sequence of horizons the root-mean-square vertical velocity $U_\tau(z)=[\overline{|w|^2}(z)]_\tau^{1/2}$ satisfies
\begin{equation}\label{eq:vel-profile}
 U_\tau(z)\le L_\tau z^\beta+\varepsilon_\tau,\qquad
 \limsup_{\tau\to\infty} L_\tau\le L,\qquad
 \lim_{\tau\to\infty}\varepsilon_\tau=0,
\end{equation}
for some constants $\beta\ge 0$ and $L\ge 0$, uniformly in $z\in(0,1)$. Then, for every $0<\delta\le 1$,
\begin{equation}\label{eq:master-layer}
 Y\ge \delta^\sigma\left(\frac12-c_\sigma L\,\delta^{\beta+1}\right),\qquad
 c_\sigma=\frac{1}{(\beta+3-\sigma)\sqrt{4m(2\beta+3)}}.
\end{equation}
For every $R>0$, the maximizing thickness in~\eqref{eq:master-layer} is
\begin{equation}\label{eq:opt-delta}
 \delta_*=\min\!\left\{1,\left(\frac{\sigma}{2(\sigma+\beta+1)c_\sigma L}\right)^{1/(\beta+1)}\right\},
\end{equation}
with $\delta_*=1$ when $L=0$.

For solutions of~\eqref{eq:boussinesq},~\eqref{eq:vel-profile} holds with the four pairs $(\beta,L)$ listed in Table~\ref{tab:vel-cases}. The first row permits either mechanical boundary condition independently on each plate; the second row uses stress-free conditions on both plates; the third row requires no slip on the lower plate (and holds whether the upper plate is no-slip or stress-free); and the fourth row uses no-slip conditions on both plates. Consequently, for every $R\ge 10^5$, the lower bounds in Table~\ref{tab:thm1-bounds} hold, with all prefactors conservatively rounded down to four decimal places. Rotation is unrestricted in three dimensions except in the last row, and whenever regimes overlap the larger bound applies.
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcl@{}}
\toprule
Regime & $\beta$ & Admissible velocity coefficient $L$ \\
\midrule
All positive and infinite $\Prn$ (either plate BC) & $1/2$ & $\sqrt{E_0/2}$ \\
Stress-free, planar all $\Prn$ or 3D $\Prn=\infty$ & $1$ & $\bigl[R^{1/2}E_0^{3/4}H_0^{1/4}/(3\sqrt{3})\bigr]^{1/2}$ \\
No slip (bottom plate), $\Prn=\infty$, arbitrary $\Omega$ & $3/2$ & $R^{1/2}(E_0 H_0)^{1/4}/\sqrt{3}$ \\
No slip (both plates), $\Prn=\infty$, $\Omega=0$ & $2$ & $\tfrac12\,3^{1/4}(1+2/\sqrt{105})\,E_0^{1/8}(R\sqrt{H_0})^{3/4}$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Wall-velocity growth exponents $\beta$ and admissible coefficients $L$ in~\eqref{eq:vel-profile} proved in Section~\ref{sec:velocity}, where $E_0=R/2$ and $H_0=1/(4m)$.}
\label{tab:vel-cases}
\end{table}

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{0.46\textwidth} c c@{}}
\toprule
Regime (as in Table~\ref{tab:vel-cases}) & Scope & $B$ (IH1) & $D_0$ (IH3) \\
\midrule
Universal & All $\Prn$, either BC, any $\Omega$ & $1.7306\,R^{-1/3}$ & $2.3044\,R^{-2/3}$ \\
Stress-free & 2D all $\Prn$ or 3D $\Prn=\infty$, any $\Omega$ & $2.0316\,R^{-5/16}$ & $3.9049\,R^{-5/8}$ \\
Rigid bottom & Top rigid or SF, $\Prn=\infty$, any $\Omega$ & $1.6518\,R^{-3/10}$ & $2.8138\,R^{-3/5}$ \\
Rigid (both) & No slip on both plates, $\Prn=\infty$, $\Omega=0$ & $1.4197\,R^{-7/24}$ & $2.1630\,R^{-7/12}$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Assumption-free algebraic lower bounds in Theorem~\ref{thm:bottom} valid for all $R\ge 10^5$, uniformly in horizontal periods. All prefactors are conservatively rounded down.}
\label{tab:thm1-bounds}
\end{table}

We give two independent proofs of the scaling exponents in Theorem~\ref{thm:bottom}. The first uses a bounded concave test function of temperature and establishes the exponents directly with slightly smaller constants; the second uses scalar comparison on a thin bottom layer and proves the sharper bound~\eqref{eq:master-layer}. Section~\ref{sec:velocity} establishes the four velocity estimates of Table~\ref{tab:vel-cases}.

\subsection{Proof of the exponents by a concave function of temperature}\label{sec:concave-proof}

Fix $0<\delta\le 1$, and set $\chi(z)=(1-z/\delta)_+^2$, $\lambda_0=\delta^2/2$, and $\phi(\tau')=\lambda_0(1-e^{-\tau'/\lambda_0})$. Since $T$ solves~\eqref{eq:boussinesq}, the composition $\phi(T)$ obeys
\[
 (\partial_t+u\cdot\nabla-\Delta)\phi(T)=\phi'(T)-\phi''(T)|\nabla T|^2.
\]
Multiply by $\chi(z)$ and integrate over $\D\times[0,\tau]$, dividing by $\tau$. Integrating the vertical diffusion term by parts twice, the upper endpoint at $z=\delta$ vanishes because $\chi(\delta)=\chi'(\delta)=0$. At the lower plate $z=0$, the boundary term $\chi\partial_z\phi-\chi'\phi$ evaluates to $[\overline{T_z}(0)]_\tau$ in IH1 (where $T=0$, $\phi(0)=0$, $\phi'(0)=1$) and to $2[\overline{\phi(T)}(0)]_\tau/\delta$ in IH3 (where $T_z=0$ and $\chi'(0)=-2/\delta$). Since $\phi(\tau')\le\tau'$ for $\tau'\ge 0$, the IH3 contribution is at most $2[\overline{T}(0)]_\tau/\delta$. Moving the bottom term to the left-hand side leaves, up to an $O(\tau^{-1})$ time-endpoint error, the right-hand side
\[
 \big\langle\chi\phi'(T)+\chi''\phi(T)-\chi\phi''(T)|\nabla T|^2+\chi' w\phi(T)\big\rangle_\tau.
\]
On $(0,\delta)$ we have $\chi''=2/\delta^2=1/\lambda_0$, so
\[
 \chi\phi'(T)+\chi''\phi(T)=1-(1-\chi)e^{-T/\lambda_0}\ge\chi,
\]
while concavity ($\phi''\le 0$) makes $-\chi\phi''(T)|\nabla T|^2\ge 0$. Incompressibility and impermeability imply $\overline{w}(z,t)=0$ for every $z,t$, so we may replace $\phi(T)$ by $\phi(T)-\lambda_0/2$ in the advective term. Because $|\phi(T)-\lambda_0/2|\le \lambda_0/2$, Cauchy--Schwarz bounds the advective loss by $(\lambda_0/2)\int_0^\delta |\chi'(z)|U_\tau(z)\,dz$. Evaluating $\int_0^\delta \chi\,dz=\delta/3$ and $\int_0^\delta |\chi'(z)|z^\beta\,dz=2\delta^{\beta}/[(\beta+1)(\beta+2)]$, and passing to the limit $\tau\to\infty$, we obtain
\begin{equation}\label{eq:concave-bound}
 Y\ge\frac{\delta^{\sigma-1}}{\sigma}
 \left[\frac{\delta}{3}-\frac{L\delta^{\beta+2}}{2(\beta+1)(\beta+2)}\right].
\end{equation}
The clipped quadratic $\phi(\tau')=\lambda_0(1-\xi_0^2)$ with $\xi_0=(1-\tau'/(2\lambda_0))_+$ yields the exact same inequality~\eqref{eq:concave-bound}, because $\phi'(\tau')=\xi_0$, $\chi\phi'+\chi''\phi-\chi=(1-\chi)(1-\xi_0^2)+\chi\xi_0(1-\xi_0)\ge 0$, and $\phi'$ is Lipschitz continuous. In either case, choosing $\delta\propto L^{-1/(\beta+1)}$ for large $L$ gives the algebraic exponents of Table~\ref{tab:thm1-bounds}.

\subsection{Proof of \texorpdfstring{\eqref{eq:master-layer}}{(8)} by thin-layer comparison}\label{sec:comparison-proof}

Fix $0<\delta\le 1$ and retain the given velocity field $u$ on the thin sublayer $\D_\delta=\T^{n-1}\times(0,\delta)$. Let $S$ solve the linear advection--diffusion equation
\[
 S_t+u\cdot\nabla S=\Delta S+1\qquad\text{in }\D_\delta\times(0,\infty),
\]
with zero initial data $S(\cdot,0)=0$, the original bottom boundary condition ($S|_{z=0}=0$ in IH1; $S_z|_{z=0}=0$ in IH3), and the artificial cold top boundary condition $S|_{z=\delta}=0$. Although the normal velocity $w$ need not vanish at $z=\delta$, the trace $T|_{z=\delta}\ge 0$ and the scalar comparison principle yield $0\le S\le T$ on $\D_\delta\times(0,\infty)$. In IH1 both $S$ and $T$ vanish at $z=0$, so the one-sided difference quotient gives $\partial_z(T-S)(0)\ge 0$; in IH3 the bottom traces satisfy $T|_{z=0}\ge S|_{z=0}$ directly (Figure~\ref{fig:thin-layer}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  >=Stealth,
  font=\footnotesize
]

\begin{scope}[xshift=0cm]
  \node[anchor=west, font=\small\bfseries] at (-0.30, 6.02) {(a) IH1: Cold bottom ($T(0)=0$)};

  \fill[green!8] (0, 0) rectangle (6.10, 2.35);
  \fill[black!4] (0, 2.35) rectangle (6.10, 4.90);

  \draw[line width=1.15pt, black] (0, 4.90) -- (6.10, 4.90);
  \draw[line width=1.15pt, black] (0, 0) -- (6.10, 0);
  \node[anchor=south west, font=\scriptsize] at (0.10, 4.95) {Cold top plate: $z=1,\ T(1)=0$};
  \node[anchor=north west, font=\scriptsize] at (0.10, -0.09) {Cold bottom plate: $z=0,\ T(0)=S(0)=0$};

  \draw[->, line width=0.65pt] (0, 0) -- (0, 5.28) node[above, font=\scriptsize] {$z$};
  \draw[->, line width=0.65pt] (0, 0) -- (6.38, 0) node[right, font=\scriptsize] {$\overline{T},\,\overline{S}$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 0) {$0$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 2.35) {$\delta$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 4.90) {$1$};

  \draw[dashed, blue!70!black, line width=0.95pt] (0, 2.35) -- (6.10, 2.35);
  \node[anchor=south west, font=\scriptsize, text=blue!70!black, fill=black!4, inner sep=1.2pt] at (0.10, 2.42)
    {Cold cap: $S(\delta)=0$};

  \foreach \xx in {4.45, 5.05, 5.65} {
    \draw[->, line width=0.75pt, teal!75!black] (\xx, 1.80) -- (\xx, 2.90);
  }
  \node[anchor=north, font=\tiny, text=teal!65!black, align=center] at (5.05, 1.72)
    {same drift $u$\\[-1pt]($w(\delta)\!\ne\!0$ allowed)};

  \draw[dotted, black!65, line width=0.95pt, samples=80, domain=0:2.35]
    plot ({2.35*(4*(\x/2.35)*(1-\x/2.35))}, \x);
  \node[anchor=west, font=\tiny, text=black!65] at (2.44, 1.48) {$C_\delta$};

  \draw[solid, green!45!black, line width=1.45pt, samples=80, domain=0:2.35]
    plot ({1.65*(4*(\x/2.35)*(1-\x/2.35)*(0.78+0.42*(\x/2.35)))}, \x);
  \node[anchor=east, font=\scriptsize\bfseries, text=green!38!black] at (1.42, 1.05) {$\overline{S}(z)$};

  \draw[solid, blue!55!black, line width=1.35pt]
    (0, 0) .. controls (2.25, 0.48) and (3.35, 1.50) .. (3.60, 2.35)
           .. controls (3.85, 3.25) and (3.45, 4.48) .. (0, 4.90);
  \node[anchor=west, font=\scriptsize\bfseries, text=blue!55!black] at (3.70, 3.55) {$\overline{T}(z)$};

  \fill[blue!55!black] (3.60, 2.35) circle (2.0pt);
  \fill[green!45!black] (0, 2.35) circle (2.0pt);
  \draw[<->, black!70, line width=0.6pt] (0.14, 2.20) -- (3.46, 2.20);
  \node[font=\tiny, fill=green!8, inner sep=0.8pt]
    at (2.34, 1.98) {\scalebox{0.90}{$0 = S(\delta) \le T(\delta)$}};

  \draw[dash dot, green!40!black, line width=0.75pt] (0, 0) -- (1.40, 0.65);
  \draw[dash dot, blue!55!black, line width=0.75pt] (0, 0) -- (2.05, 0.44);
  \node[anchor=south west, font=\tiny, align=left, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, draw=black!25]
    at (2.40, 0.14) {Slope comparison at $z=0$:\\[1pt]$\partial_z \overline{S}(0) \le \partial_z \overline{T}(0)$};

  \node[anchor=north west, draw=green!40!black, fill=green!7, rounded corners=2pt, inner sep=4pt, font=\scriptsize, align=left, text width=5.95cm]
    at (-0.05, -0.78) {
      \textbf{IH1 Flux Balance (linear in $\delta$):}\\[2pt]
      $B \ge \tfrac12 \delta - c_1 L \delta^{\beta+2}$ \ $\implies$ \ $B \gtrsim L^{-1/(\beta+1)}$
    };
\end{scope}

\begin{scope}[xshift=8.05cm]
  \node[anchor=west, font=\small\bfseries] at (-0.30, 6.02) {(b) IH3: Insulated bottom ($T_z(0)=0$)};

  \fill[green!8] (0, 0) rectangle (6.10, 2.35);
  \fill[black!4] (0, 2.35) rectangle (6.10, 4.90);

  \draw[line width=1.15pt, black] (0, 4.90) -- (6.10, 4.90);
  \fill[pattern=north east lines, pattern color=black!45] (0, -0.22) rectangle (6.10, 0);
  \draw[line width=1.15pt, black] (0, 0) -- (6.10, 0);
  \node[anchor=south west, font=\scriptsize] at (0.10, 4.95) {Cold top plate: $z=1,\ T(1)=0$};
  \node[anchor=north west, font=\scriptsize] at (0.10, -0.26) {Insulated floor: $z=0,\ T_z(0)=S_z(0)=0$};

  \draw[->, line width=0.65pt] (0, 0) -- (0, 5.28) node[above, font=\scriptsize] {$z$};
  \draw[->, line width=0.65pt] (0, 0) -- (6.38, 0) node[right, font=\scriptsize] {$\overline{T},\,\overline{S}$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 0) {$0$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 2.35) {$\delta$};
  \node[anchor=east, font=\scriptsize] at (-0.08, 4.90) {$1$};

  \draw[dashed, blue!70!black, line width=0.95pt] (0, 2.35) -- (6.10, 2.35);
  \node[anchor=south west, font=\scriptsize, text=blue!70!black, fill=black!4, inner sep=1.2pt] at (0.10, 2.42)
    {Cold cap: $S(\delta)=0$};

  \foreach \xx in {4.45, 5.05, 5.65} {
    \draw[->, line width=0.75pt, teal!75!black] (\xx, 1.80) -- (\xx, 2.90);
  }
  \node[anchor=north, font=\tiny, text=teal!65!black, align=center] at (5.05, 1.72)
    {same drift $u$\\[-1pt]($w(\delta)\!\ne\!0$ allowed)};

  \draw[dotted, black!65, line width=0.95pt, samples=80, domain=0:2.35]
    plot ({2.75*(1 - (\x/2.35)^2)}, \x);
  \node[anchor=west, font=\tiny, text=black!65] at (2.18, 1.38) {$C_\delta$};

  \draw[solid, green!45!black, line width=1.45pt, samples=80, domain=0:2.35]
    plot ({2.12*(1 - (\x/2.35)^2)*(1 - 0.16*(\x/2.35))}, \x);
  \node[anchor=east, font=\scriptsize\bfseries, text=green!38!black] at (1.52, 0.90) {$\overline{S}(z)$};

  \draw[solid, blue!55!black, line width=1.35pt]
    (3.95, 0) .. controls (3.95, 0.95) and (3.65, 1.75) .. (3.25, 2.35)
              .. controls (2.65, 3.25) and (1.90, 4.38) .. (0, 4.90);
  \node[anchor=west, font=\scriptsize\bfseries, text=blue!55!black] at (2.75, 3.55) {$\overline{T}(z)$};

  \fill[green!45!black] (2.12, 0) circle (2.2pt);
  \fill[blue!55!black] (3.95, 0) circle (2.2pt);
  \fill[blue!55!black] (3.25, 2.35) circle (2.0pt);
  \fill[green!45!black] (0, 2.35) circle (2.0pt);
  \draw[<->, black!80, line width=0.75pt] (2.22, 0.22) -- (3.85, 0.22);
  \node[anchor=south west, font=\tiny, align=left, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, draw=black!25]
    (tracebox) at (4.18, 0.14) {Direct trace at $z=0$:\\[1pt]$\overline{S}(0)\le\overline{T}(0)$};
  \draw[->, >=Stealth, black!75, line width=0.60pt]
    (tracebox.north west) to[out=160, in=35] (3.12, 0.28);

  \node[anchor=north west, draw=green!40!black, fill=green!7, rounded corners=2pt, inner sep=4pt, font=\scriptsize, align=left, text width=5.95cm]
    at (-0.05, -0.78) {
      \textbf{IH3 Integrated Flux (quadratic in $\delta$):}\\[2pt]
      $D_0 \ge \tfrac12 \delta^2 - c_2 L \delta^{\beta+3}$ \ $\implies$ \ $D_0 \gtrsim L^{-2/(\beta+1)}$
    };
\end{scope}

\end{tikzpicture}
\caption{Local thin-layer comparison auxiliary problem $0\le S\le T$ on $(0,\delta)\subset(0,1)$ with artificial cold cap $S(\delta)=0$ and sublayer conductive profile $C_\delta(z)=\delta^2 C(z/\delta)$ for (a)~IH1 (slope comparison giving linear $\delta^1$) and (b)~IH3 (trace comparison giving quadratic $\delta^2$).}
\label{fig:thin-layer}
\end{figure}

Integrating the flux balance for $S$ over $(0,\delta)$ just as in~\eqref{eq:flux}, and letting $Y_\tau$ denote $[\overline{T_z}(0)]_\tau$ in IH1 or $[\overline{T}(0)]_\tau$ in IH3, we obtain
\begin{equation}\label{eq:layer-flux}
 Y_\tau\ge \frac{\delta^\sigma}{2}-\delta^{\sigma-2}\int_0^\delta [\overline{wS}]_\tau\,dz+o(1).
\end{equation}
The time-endpoint error is $o(1)$ as $\tau\to\infty$ at fixed $\delta$ because $0\le S\le T$ gives $\|S(\tau)\|_{2,\D_\delta}\le\|T(\tau)\|_2=O(\sqrt{1+\tau})$. Furthermore, the advective boundary flux $\int_{\{z=\delta\}} wS^2/2$ vanishes identically in the energy identity for $S$ because $S|_{z=\delta}=0$.

Let $C_\delta(z)=\delta^2 C(z/\delta)$ be the conductive profile on $(0,\delta)$ and put $G=S-C_\delta/2$. Testing the equation for $S$ by $S$ on $\D_\delta$ and using $\int_0^\delta \overline{S}\,dz=\int_0^\delta C_\delta'\overline{S_z}\,dz$ yields the shifted energy identity
\begin{equation}\label{eq:shifted-energy}
 \int_0^\delta [\overline{|\nabla G|^2}]_\tau\,dz
 =\frac{\delta^3}{4m}-\frac{\|S(\tau)\|_{2,\D_\delta}^2}{2\tau}
 \le\frac{\delta^3}{4m}.
\end{equation}
Because $\overline{w}=0$ at each height, we may replace $S$ by $G$ inside~\eqref{eq:layer-flux}. Let $K_\delta(z,y)$ be the Green kernel of $-\partial_{zz}$ on $(0,\delta)$ with the homogeneous boundary conditions of $G$ (zero at $z=\delta$ and the original bottom condition at $z=0$):
\[
 K_\delta(z,y)=
 \begin{cases}
  \min(z,y)-zy/\delta & \text{in IH1},\\
  \delta-\max(z,y) & \text{in IH3}.
 \end{cases}
\]
Both kernels are nonnegative. Pairing $G_z$ with $\partial_z(-\partial_{zz})^{-1}w$ (subject to the same homogeneous boundary conditions), applying Cauchy--Schwarz together with~\eqref{eq:shifted-energy}, and bounding the two-height correlation $[\overline{w(z)w(y)}]_\tau\le U_\tau(z)U_\tau(y)$ yields
\begin{equation}\label{eq:green-cs}
 \left|\int_0^\delta [\overline{wS}]_\tau\,dz\right|
 \le\frac{\delta^{3/2}}{2\sqrt{m}}
 \left(\int_0^\delta\!\!\int_0^\delta K_\delta(z,y)\,U_\tau(z)U_\tau(y)\,dz\,dy\right)^{1/2}.
\end{equation}
On the unit interval $(0,1)$, solving $-\phi_0''=x^\beta$ with the homogeneous boundary conditions gives $\phi_0(x)=(x-x^{\beta+2})/[(\beta+1)(\beta+2)]$ in IH1 and $\phi_0(x)=(1-x^{\beta+2})/[(\beta+1)(\beta+2)]$ in IH3. Pairing $\phi_0(x)$ with $x^\beta$ and rescaling to $(0,\delta)$ produces
\[
 \int_0^\delta\!\!\int_0^\delta K_\delta(z,y)\,z^\beta y^\beta\,dz\,dy
 =\frac{\delta^{2\beta+3}}{(\beta+3-\sigma)^2(2\beta+3)}.
\]
Inserting~\eqref{eq:vel-profile} into~\eqref{eq:green-cs}, combining with~\eqref{eq:layer-flux}, and letting $\tau\to\infty$ proves~\eqref{eq:master-layer}. Differentiating~\eqref{eq:master-layer} in $\delta$ gives the unique maximizer~\eqref{eq:opt-delta}, at which an interior optimum satisfies $Y\ge (\beta+1)\delta_*^\sigma/[2(\sigma+\beta+1)]$. For all four rows of Table~\ref{tab:vel-cases}, $\delta_*<0.167$ at $R=10^5$ and decreases monotonically for all larger $R$; the rational and interval verification of the prefactors in Table~\ref{tab:thm1-bounds} is summarized in Appendix~\ref{app:verification}.

\section{From dissipation to vertical velocity near a wall}\label{sec:velocity}

In the mode estimates of this section, norms without a time subscript are spatial $L^2$ norms. Every limiting bound on $U_\tau$ below follows from a finite-window inequality, so the stated coefficient applies uniformly in $z$ before taking $\tau\to\infty$.

\subsection{Universal bound at all Prandtl numbers}\label{sec:vel-universal}

Incompressibility gives $w_z=-\nabla_h\cdot u_h$. By horizontal Parseval's identity,
\[
 \|w_z\|_2^2=\|\nabla_h\cdot u_h\|_2^2\le \|\nabla_h u_h\|_2^2.
\]
Since both $\|w_z\|_2^2$ and $\|\nabla_h u_h\|_2^2$ appear in $\|\nabla u\|_2^2$, we have $\|w_z\|_2^2\le \tfrac12\|\nabla u\|_2^2$. Integrating $w_z$ from $z=0$ (where $w=0$) and applying Cauchy--Schwarz yields $U_\tau(z)^2\le \tfrac12 z\langle|\nabla u|^2\rangle_\tau$. Passing to the limit and using $E\le E_0$ from~\eqref{eq:global-bounds} proves the first row of Table~\ref{tab:vel-cases}.

\subsection{Stress-free plates}\label{sec:stress-free}

Define the horizontal vorticity vector $\xi=\nabla_h w-\partial_z u_h$. On both stress-free plates we have $\xi=0$; moreover $\Delta w=\nabla_h\cdot\xi$, and the curl identity together with the stress-free boundary conditions implies $\|\xi\|_2^2\le\|\nabla u\|_2^2$. Let $V=\limsup_{\tau\to\infty}\langle|\nabla\xi|^2\rangle_\tau$ along the chosen sequence of horizons.

In two dimensions without rotation, $\xi$ is a scalar satisfying
\[
 \Prn^{-1}(\partial_t+u\cdot\nabla)\xi=\Delta\xi+R\,\partial_x T.
\]
Testing by $\xi$, discarding the nonnegative terminal enstrophy, and applying Cauchy--Schwarz yields $V\le R\sqrt{EH}$.

In three dimensions at $\Prn=\infty$ (with arbitrary $\Omega\ge 0$), test the Stokes momentum equation in~\eqref{eq:boussinesq} by $-\Delta u$. The pressure vanishes because $\nabla\cdot\Delta u=0$ and $\Delta w=0$ on $z=0,1$; the Coriolis term $\int(\Omega e_z\times u)\cdot(-\Delta u)$ vanishes after integrating by parts, using $\partial_z u_h=0$ and $w=0$ on the plates together with skew symmetry. Horizontal integration by parts gives
\begin{equation}\label{eq:stokes-sf}
 \|\Delta u\|_2^2=-R\int_\D T\Delta w=R\int_\D \nabla_h T\cdot\xi,
\end{equation}
which requires no boundary trace of $T$ at the lower plate. Extending $u_h$ evenly and $w$ oddly across both plates and applying Parseval gives $\|\nabla\xi\|_2^2\le\|\Delta u\|_2^2$, so $V\le R\sqrt{EH}$ holds in three dimensions at $\Prn=\infty$ with arbitrary rotation as well. (Equivalently,~\eqref{eq:stokes-sf} is obtained by projecting onto finitely many solenoidal sine--cosine modes and passing to the limit, avoiding any pressure trace in the weak setting.)

\begin{lemma}[Quantitative stress-free trace inequality]\label{lem:sf-trace}
For a nonzero horizontal wavevector of modulus $k>0$, let $\eta(z)$ be the component of $\widehat{\xi}(z)$ parallel to that wavevector. For every $\lambda>0$ and $r=\min(z,1-z)$,
\begin{equation}\label{eq:sf-trace}
 |\widehat{w}(z)|^2\le
 \frac{r^2 k}{2\bigl(k+\sqrt{k^2+\lambda^2}\bigr)^2}
 \int_0^1\bigl(|\eta'|^2+(k^2+\lambda^2)|\eta|^2\bigr)\,dz.
\end{equation}
\end{lemma}

\begin{proof}
By vertical reflection symmetry it suffices to consider $r=z$ near the lower plate. In the orthonormal sine basis $\{\sqrt{2}\sin(j\pi z)\}_{j\ge 1}$, the mode equation $(\partial_{zz}-k^2)\widehat{w}=ik\,\eta$ gives coefficients $\widehat{w}_j=-ik\,\eta_j/(k^2+j^2\pi^2)$. The squared dual norm of point evaluation $\eta\mapsto\widehat{w}(z)$ with respect to the weighted $H^1_0(0,1)$ norm on the right-hand side of~\eqref{eq:sf-trace} is therefore
\[
 \sum_{j\ge 1}\frac{2k^2\sin^2(j\pi z)}{(k^2+j^2\pi^2)^2(k^2+j^2\pi^2+\lambda^2)}.
\]
Since $|\sin(j\pi z)|\le j\pi z$, this sum is bounded above by $z^2$ times the squared dual norm of the derivative functional $\eta\mapsto\widehat{w}'(0)$ (a comparison of functional norms independent of the particular flow). Solving the mode ODE explicitly gives $\widehat{w}'(0)=-ik\int_0^1 [\sinh(k(1-y))/\sinh k]\,\eta(y)\,dy$, whose kernel has modulus at most $k e^{-ky}$. Extending $|\eta|$ by zero to $[0,\infty)$ preserves its zero trace at $0$ without increasing its weighted $H^1$ norm. Setting $\omega_k=\sqrt{k^2+\lambda^2}$, the solution of $-\phi_1''+\omega_k^2\phi_1=e^{-ky}$ vanishing at $0$ and $\infty$ is
\[
 \phi_1(y)=\frac{e^{-ky}-e^{-\omega_k y}}{\omega_k^2-k^2},\qquad
 \int_0^\infty e^{-ky}\phi_1(y)\,dy=\frac{1}{2k(k+\omega_k)^2}.
\]
The last integral is the squared dual norm for the half-line source $e^{-ky}$; multiplying by $k^2$ yields~\eqref{eq:sf-trace}.
\end{proof}

Over $k>0$, the prefactor $k/[2(k+\sqrt{k^2+\lambda^2})^2]$ attains its maximum $1/(6\sqrt{3}\,\lambda)$ at $k=\lambda/\sqrt{3}$. Because the horizontal zero mode of $w$ vanishes, summing~\eqref{eq:sf-trace} over all nonzero wavevectors, averaging over $[0,\tau]$, and taking the infimum over $\lambda>0$ \emph{window by window} before passing to the limit yields $U_\tau(z)\le L_\tau r$, with limiting coefficient
\begin{equation}\label{eq:sf-L}
 L^2=\inf_{\lambda>0}\frac{V+\lambda^2 E}{6\sqrt{3}\,\lambda}
 =\frac{\sqrt{EV}}{3\sqrt{3}}
 \le\frac{R^{1/2}E^{3/4}H^{1/4}}{3\sqrt{3}}.
\end{equation}
The infimum formula handles $E=0$ automatically. Substituting~\eqref{eq:global-bounds} into~\eqref{eq:sf-L} proves the second row of Table~\ref{tab:vel-cases}.

\subsection{Rigid bottom plate at infinite Prandtl number with rotation}\label{sec:vel-rigid-rot}

At $\Prn=\infty$ with arbitrary $\Omega\ge 0$, test the Stokes momentum equation in~\eqref{eq:boussinesq} by $-\Delta_h u$. Horizontal differentiation preserves both no-slip and stress-free boundary conditions on the plates, so pressure and Coriolis terms vanish identically and
\[
 \|\nabla_h\nabla u\|_2^2=R\int_\D \nabla_h w\cdot\nabla_h T.
\]
Using $w_{zz}=-\nabla_h\cdot\partial_z u_h$ and horizontal Parseval gives $\|w_{zz}\|_2^2\le\|\nabla_h\partial_z u_h\|_2^2\le\|\nabla_h\nabla u\|_2^2$, whence $\limsup_{\tau\to\infty}\langle|w_{zz}|^2\rangle_\tau\le R\sqrt{EH}$ (carried out first on finitely many horizontal modes if needed). Because the lower plate is rigid, $w=w_z=0$ at $z=0$; integrating $w_{zz}$ twice from $z=0$ uses the squared kernel norm $\int_0^z(z-y)^2\,dy=z^3/3$ and yields $U_\tau(z)\le \langle|w_{zz}|^2\rangle_\tau^{1/2} z^{3/2}/\sqrt{3}$. Note that this argument uses the no-slip condition only at $z=0$ and holds equally if the upper plate is stress-free. Substituting~\eqref{eq:global-bounds} proves the third row of Table~\ref{tab:vel-cases}.

\subsection{Improved rigid-plate bound without rotation}\label{sec:vel-rigid-norot}

At $\Prn=\infty$ and $\Omega=0$, eliminating the pressure from the Stokes equation gives, for each horizontal wavevector of modulus $k>0$, the fourth-order boundary-value problem
\begin{equation}\label{eq:stokes-ode}
 (\partial_{zz}-k^2)^2 v=R k^2 \theta_k,\qquad
 v=v'=0\quad\text{at }z=0,1,
\end{equation}
where $v=\widehat{w}$ and $\theta_k=\widehat{T}$. (If the upper plate is stress-free, $v(1)=v''(1)=0$; the clamped constant $1/\sqrt{420}$ below uses $v'(1)=0$ as well as $v'(0)=0$, while Section~\ref{sec:vel-rigid-rot} applies directly to mixed plates.) In this subsection all norms are vertical $L^2(0,1)$ norms. Put $A=\|v''\|_2$, $F=\|v^{(4)}\|_2$, and $M_k=R\|\theta_k\|_2$, and let $e_k$ and $H_k=k^2\|\theta_k\|_2^2$ denote the contributions of this wavevector to $\|\nabla u\|_2^2$ and $\|\nabla_h T\|_2^2$, respectively.

Testing~\eqref{eq:stokes-ode} by $\overline{v}$ gives
\[
 A^2+2k^2\|v'\|_2^2+k^4\|v\|_2^2\le M_k k^2\|v\|_2.
\]
Completing the square yields $A\le M_k/2$ and $k^2\|v\|_2\le M_k$. From~\eqref{eq:stokes-ode} and the triangle inequality we then have $F\le 2k^2 A+k^4\|v\|_2+k^2 M_k\le 3k^2 M_k$. Incompressibility ($v''=-i k_h\cdot\partial_z\widehat{u}_h$) provides the complementary bound $A\le k\sqrt{e_k}$.

We now derive a sharp pointwise interpolation inequality for $v''$. The clamped conditions $v=v'=0$ at $0,1$ imply $v''\perp\{1,z\}$ in $L^2(0,1)$. In the representation $v(z)=\int_0^1(z-y)_+ v''(y)\,dy$, projecting the kernel $(z-y)_+$ orthogonally off $\mathrm{span}\{1,y\}$ leaves a residual whose squared $L^2(0,1)$ norm is
\[
 \frac{z^3}{3}-4\left(\frac{z^2}{2}\right)^2
 +12\frac{z^2}{2}\frac{z^3}{6}-12\left(\frac{z^3}{6}\right)^2
 =\frac{z^3(1-z)^3}{3}.
\]
Integrating over $z\in(0,1)$ gives $\|v\|_2\le A/\sqrt{420}$. Since $A^2\le\|v\|_2 F$, either $v\equiv 0$ or $F\ge\sqrt{420}\,A$. In the latter case, set $\ell_0=2\sqrt{A/F}\le 2\cdot 420^{-1/4}<1/2$. For any $z\in[0,1]$, choose a sign $\pm$ such that the segment from $z$ to $z\pm\ell_0$ lies inside $[0,1]$, and average $q=v''$ against the weight $4-6x$ on $0<x<1$, whose zeroth and first moments equal $1$ and $0$:
\[
 q(z)=\int_0^1 (4-6x)\,q(z\pm\ell_0 x)\,dx-\ell_0^2\int_0^1 K_{\mathrm{T}}(y)\,q''(z\pm\ell_0 y)\,dy,
\]
where the Taylor remainder kernel $K_{\mathrm{T}}(y)=\int_y^1(4-6x)(x-y)\,dx=-y(1-y)^2$ has squared $L^2(0,1)$ norm $1/105$. Because $\|4-6x\|_2=2$, Cauchy--Schwarz yields
\[
 |v''(z)|\le 2\ell_0^{-1/2}A+\frac{\ell_0^{3/2}}{\sqrt{105}}\,F
 =\sqrt{2}\bigl(1+2/\sqrt{105}\bigr)\,A^{3/4}F^{1/4}.
\]
Substituting $A^{3/4}\le(k\sqrt{e_k})^{1/4}(M_k/2)^{1/2}$, $F^{1/4}\le(3k^2 M_k)^{1/4}$, and $M_k=k^{-1}R\sqrt{H_k}$, the factors $k^{1/4}k^{1/2}k^{-3/4}$ cancel identically, leaving
\[
 |v''(z)|\le 3^{1/4}\bigl(1+2/\sqrt{105}\bigr)\,e_k^{1/8} R^{3/4} H_k^{3/8}.
\]
Squaring, summing over all nonzero horizontal wavevectors, averaging in time, and applying H\"older's inequality with exponents $4$ and $4/3$ bounds $[\overline{|w_{zz}|^2}(z)]_\tau^{1/2}$ uniformly in $z$, with $E$ and $H$ replacing $e_k$ and $H_k$. Integrating twice from $z=0$ (where $w=w_z=0$) multiplies this uniform bound by $z^2/2$, proving the fourth row of Table~\ref{tab:vel-cases}. The mode ODE~\eqref{eq:stokes-ode} supplies the required fourth vertical derivative whenever $\theta_k\in L^2$.

\section{Energy solutions and weak wall flux}\label{sec:energy}

Assume that $(u,T)$ is a weak solution of~\eqref{eq:boussinesq} satisfying the boundary conditions in the energy formulation, with finite initial $L^2$ data $(u_{\mathrm{in}},T_{\mathrm{in}})$, weak continuity in $L^2$ for the evolving fields, $u,T\in L^2_{\mathrm{loc}}([0,\infty);H^1(\D))$, local $L^\infty$-in-time $L^2$-bounds on the evolving fields, and the energy inequalities~\eqref{eq:energy} for almost every terminal time $\tau>0$. At $\Prn=\infty$, impose the weak Stokes balance almost everywhere in time. All estimates below are \emph{a priori}: we make no claim of uniqueness or global classical smoothness for three-dimensional finite-Prandtl flow.

We define $B=\tfrac12-Q_*$ by the volume balance of Section~\ref{sec:equations}, without assuming a pointwise normal derivative of $T$ at the bottom plate; in IH3 the bottom trace $\overline{T}(0)$ exists in $L^2_{\mathrm{loc}}$ by the $H^1$ energy assumption. The flux identity~\eqref{eq:flux} holds in the sense of distributions on $(0,1)$, with $J_\tau(0)=0$ in IH3 and the integration constant in IH1 fixed by $\int_0^1 J_\tau\,dz=\langle wT\rangle_\tau$. By~\eqref{eq:energy}, the primitive of the endpoint term in~\eqref{eq:flux} is $O(\tau^{-1/2})$ uniformly in $z$.

\subsection{Transfer of the thin-layer estimates}\label{sec:weak-transfer}

Fix an admissible horizon $\tau\ge 1$ at which~\eqref{eq:energy} holds. Choose smooth, divergence-free, impermeable drifts $u_j$ converging strongly to $u$ in $L^2(0,\tau;H^1(\D))$. Explicitly, extend $u_h$ evenly and $w$ oddly across $z=0$ and $z=1$ to a periodic field on $\T^{n-1}\times(-1,1)$; impermeability eliminates jumps across the plates and preserves $\nabla\cdot u=0$. Convolving with a periodic spatial mollifier that is even in $z$ and smoothing in time after temporal extension yields smooth solenoidal approximants preserving $w_j=0$ on $z=0,1$.

Let $T_j$ solve the linear heat equation on $\D\times(0,\tau)$ with drift $u_j$, unit source, the original thermal boundary conditions, and zero initial temperature. By comparison, $0\le T_j(x,s)\le s$, and its differential energy identity together with vertical Poincar\'e bounds $\|T_j(s)\|_2$ uniformly in $j$ and $s$ via Gr\"onwall's inequality. (To justify smooth testing across the initial corner $s=0$, switch the unit source on smoothly over $[0,\eta]$ with flat initial derivative and let $\eta\downarrow 0$ at fixed $j,\tau$; the linear energy estimate gives convergence, and the same regularization applies in the thin comparison sublayer.)

Set $Z_j=T-T_j$. Add the weak thermal inequality for $T$ and the energy equality for $T_j$, and subtract the sum of the weak equation for $T$ tested with $T_j$ and the strong equation for $T_j$ tested with $T$; the time cross-terms $\int T\partial_t T_j$ combine with $\int T_j\partial_t T$ into $\frac{d}{dt}\int T T_j$ and both unit source terms cancel. Because $u,T\in L^\infty(0,\tau;L^2)\cap L^2(0,\tau;H^1)\hookrightarrow L^4(0,\tau;L^3)$ in three dimensions as well as two, we have $uT\in L^2(0,\tau;L^{3/2})$, which pairs continuously with $\nabla T_j\in L^2(0,\tau;L^3)$ while $T_j\in L^2(0,\tau;H^2)$ and $\partial_t T_j\in L^2(0,\tau;L^2)$, justifying the cross identity by smooth approximation. Integrating $-\int_\D T(u-u_j)\cdot\nabla T_j=\int_\D T_j(u-u_j)\cdot\nabla T$ by parts and using $\int_\D (u-u_j)\cdot\nabla(T_j^2/2)=0$, we obtain
\[
 \frac12\|Z_j(\tau)\|_2^2+\int_0^\tau\|\nabla Z_j\|_2^2\,ds
 \le\frac12\|T_{\mathrm{in}}\|_2^2+\int_0^\tau\!\!\int_\D T_j(u-u_j)\cdot\nabla Z_j.
\]
Using $0\le T_j\le\tau$ and Young's inequality gives
\begin{equation}\label{eq:weak-diff}
 \|Z_j(\tau)\|_2^2+\int_0^\tau\|\nabla Z_j\|_2^2\,ds
 \le\|T_{\mathrm{in}}\|_2^2+\tau^2\int_0^\tau\|u-u_j\|_2^2\,ds.
\end{equation}
Let $j\to\infty$ at fixed $\tau$. Combining~\eqref{eq:weak-diff} with vertical Poincar\'e and the preliminary dissipation bound of Section~\ref{sec:prelim} gives
\[
 \limsup_{j\to\infty}\bigl|\langle wT-w_j T_j\rangle_\tau\bigr|\le C_R\,\tau^{-1/2},
\]
where $C_R$ may depend on the initial data. In IH3, the bottom traces differ by the same order because $Z_j$ vanishes at $z=1$. In IH1, the smooth bottom flux average $[\overline{\partial_z T_j}(0)]_\tau$ equals $\tfrac12-\langle w_j T_j\rangle_\tau+O(\tau^{-1})$ uniformly in $j$. In the thin comparison layer $\D_\delta$, the auxiliary solution $S_j$ satisfies $0\le S_j\le T_j$, so its endpoint error also vanishes uniformly in $j$ for fixed $\delta$. Finally, the root-mean-square velocities obey $U_{\tau,j}(z)\le U_\tau(z)+\langle|\partial_z(w_j-w)|^2\rangle_\tau^{1/2}$ uniformly in $z$, whose error vanishes as $j\to\infty$ before the long-time limit. Thus both~\eqref{eq:concave-bound} and the thin-layer bound~\eqref{eq:master-layer} (via~\eqref{eq:layer-flux} and~\eqref{eq:green-cs} on the smooth sublayer problems) transfer verbatim to $(u,T)$ even though $u_j$ need not solve the momentum equation.

Now let $\tau\to\infty$. Applying~\eqref{eq:master-layer} with the universal velocity bound of Section~\ref{sec:vel-universal} (using the preliminary finite dissipation bound of Section~\ref{sec:prelim}) and arbitrarily small fixed $\delta>0$ yields $Y\ge 0$, which proves $Q\le 1/2$ without presuming a sign for any weak wall derivative. Hence~\eqref{eq:global-bounds} holds without circularity, signed initial temperatures are permitted by~\eqref{eq:weak-diff}, and restricting horizons to admissible times leaves the long-time extrema unchanged by time continuity of the integrals.

\subsection{The planar enstrophy inequality}\label{sec:planar-enstrophy}

In two dimensions at finite $\Prn$ with stress-free boundaries, the condition $u\in L^2_{\mathrm{loc}}([0,\infty);H^1(\D))$ guarantees that $u(t_0)\in H^1(\D)$ for almost every $t_0>0$. Fix such a starting time $t_0>0$; because the kinetic and thermal energies are locally integrable, omitting the fixed initial interval $[0,t_0]$ leaves all long-time averages $\limsup$ and $\liminf$ over $[t_0,t_0+\tau]$ identical to those over $[0,\tau]$.

Holding the actual temperature $T$ fixed on $[t_0,t_0+\tau]$ as a known forcing, let $P_j$ denote the orthogonal Fourier projection onto the first $j$ solenoidal modes that are even in $u_h$ and odd in $w$ on the doubled vertical interval $(-1,1)$ (extending $RT e_z$ oddly; any jump at $z=0$ in IH3 is harmless because only $\partial_x T$ enters the curl), and solve the finite-dimensional forced Galerkin ODE $\Prn^{-1}(\partial_t u_j+P_j(u_j\cdot\nabla u_j))=\Delta u_j+P_j(RT e_z)$ with initial data $u_j(t_0)=P_j u(t_0)$. Because $P_j$ commutes with $-\Delta$ on this periodic basis, testing by $-\Delta u_j$ eliminates the projected nonlinearity identically---since $\int_\D (u_j\cdot\nabla\xi_j)\xi_j=0$ for the vorticity $\xi_j=\nabla^\perp\cdot u_j$ by periodicity and incompressibility---leaving the exact enstrophy identity with right-hand side $R\int_\D \xi_j\partial_x T$.

On every fixed interval $[t_0,t_0+\tau]$, the kinetic and enstrophy balances yield uniform bounds on $u_j$ in $L^\infty(t_0,t_0+\tau;H^1)$ and $L^2(t_0,t_0+\tau;H^2)$, with the spatially constant horizontal mode preserved from $u(t_0)$, while the Galerkin equation bounds $\partial_t u_j$ uniformly in $L^2(t_0,t_0+\tau;H^{-1})$. Aubin--Lions compactness produces a subsequence converging strongly in $L^2(t_0,t_0+\tau;L^2)$ with curls converging weakly in $L^2(t_0,t_0+\tau;H^1)$ to a weak solution $\tilde u$ of the forced planar Navier--Stokes equation with initial datum $u(t_0)$ and forcing $RT e_z$. This limit coincides with the given energy solution $u$: since $u,\tilde u\in L^4(t_0,t_0+\tau;L^4)$ (by two-dimensional Ladyzhenskaya interpolation, giving $\partial_t d\in L^2(t_0,t_0+\tau;H^{-1})$ for $d=\tilde u-u$), testing the difference equation against $d$ bounds the convective difference by $\|\nabla u\|_2\|d\|_4^2\le C\|\nabla u\|_2\|d\|_2(\|\nabla d\|_2+\|d\|_2)$, so Young's inequality and Gr\"onwall's lemma yield $d\equiv 0$. Weak lower semicontinuity of the enstrophy dissipation therefore establishes the enstrophy inequality from $t_0$ onward, justifying Section~\ref{sec:stress-free} for planar energy solutions.

\section{Rotation-dependent bounds at infinite Prandtl number}\label{sec:rotating}

Throughout this section, let both plates be stress-free, $\Prn=\infty$, and $\Omega>0$. Introduce the reduced Rayleigh number $\rho$ and constants
\begin{equation}\label{eq:rot-consts}
 \rho=R\,\Omega^{-4/3}=R\,\Ek^{4/3},\qquad
 A_*=\frac{2^{2/3}}{3}\sqrt{\frac{36}{5\pi}},\qquad
 C_*=\sqrt{3/4}\,A_*,
\end{equation}
together with the two positive rotation thresholds
\[
 \rho_1=\frac{144}{11 A_*\sqrt{3/8}}\approx 26.6869,\qquad
 \rho_2=\frac{72}{17 A_*\sqrt{3/8}}\approx 8.6340.
\]

\begin{theorem}[Rotation-dependent bottom and mean-temperature bounds]\label{thm:rotating}
For three-dimensional stress-free solutions of~\eqref{eq:boussinesq} at $\Prn=\infty$ and $\Omega>0$, with the notation of Theorem~\ref{thm:bottom}, every $0<\delta\le 1$ satisfies
\begin{equation}\label{eq:rot-bottom}
 Y\ge\delta^\sigma\left(\frac12-\frac{A_*\sqrt{3/8}}{4m}\,\rho\,\delta^{5/6}\right).
\end{equation}
Optimizing over $\delta\in(0,1]$ yields the explicit bounds
\begin{equation}\label{eq:rot-explicit}
 B\ge\frac{5}{22}\min\!\bigl(1,\,(\rho/\rho_1)^{-6/5}\bigr),\qquad
 D_0\ge\frac{5}{34}\min\!\bigl(1,\,(\rho/\rho_2)^{-12/5}\bigr),
\end{equation}
which in particular give $B\ge\min(\frac{5}{22},\,11.6978\,\rho^{-6/5})$ and $D_0\ge\min(\frac{5}{34},\,25.9655\,\rho^{-12/5})$, and one may always take the maximum of~\eqref{eq:rot-bottom} and~\eqref{eq:master-layer}. Moreover, for IH1 in both the full system~\eqref{eq:boussinesq} and the asymptotically reduced rapidly rotating model~\eqref{eq:nhqg} below,
\begin{equation}\label{eq:rot-mean}
 \Theta_*\ge 0.83697\,\rho^{-3/4}-2.73646\,\rho^{-3/2}
 \qquad(\rho\ge 9.081).
\end{equation}
\end{theorem}

In the reduced NH-QG model~\eqref{eq:nhqg}, Zhang et al.~\cite[Theorem~1]{Zhang2026} proved three branches: exact conduction ($\Theta_*=1/12$ for $\rho\le 5.824$), an intermediate branch ($1.132\,\rho^{-6/7}-1.606\,\rho^{-9/7}$ for $5.824\le\rho<19.18$), and a large-$\rho$ branch ($0.6599\,\rho^{-3/4}-1.512\,\rho^{-3/2}$ for $\rho\ge 19.18$). Our bound~\eqref{eq:rot-mean} holds for all $\rho\ge 9.081$ in the full rotating Stokes--Boussinesq system~\eqref{eq:boussinesq} as well as in~\eqref{eq:nhqg}, strictly exceeds their entire large-$\rho$ branch ($\rho\ge 19.18$), and exceeds their full three-regime NH-QG lower bound for all $\rho\ge 14.33$ (crossing their intermediate branch near $\rho\approx 14.32$; Figure~\ref{fig:quantitative}(a)), while their conduction and intermediate NH-QG branches lie above~\eqref{eq:rot-mean} below that crossover.

\subsection{A velocity estimate using horizontal derivatives}\label{sec:rot-vel}

Let $\Lambda=(-\Delta_h)^{1/2}$ be the horizontal Fourier multiplier $k$, with $\Lambda^{-1}$ defined to be zero on horizontally constant functions. For each horizontal wavevector of modulus $k>0$ and vertical wavenumber $\ell=j\pi$ ($j\ge 1$), set $\mu=k^2+\ell^2$. Expand $w$ in orthonormal vertical sines $\sqrt{2}\sin(\ell z)$ and the velocity components parallel and perpendicular to the horizontal wavevector, along with pressure, in orthonormal cosines $\sqrt{2}\cos(\ell z)$, denoting their coefficients by $W, U_\parallel, U_\perp, \widehat{p}$ and the sine coefficient of $T$ by $T_{kj}$. The rotating Stokes equations read
\[
 ik U_\parallel+\ell W=0,\qquad
 \mu U_\parallel-\Omega U_\perp=-ik\widehat{p},\qquad
 \mu U_\perp+\Omega U_\parallel=0,\qquad
 \mu W=\ell\widehat{p}+R T_{kj}.
\]
Eliminating $U_\parallel, U_\perp, \widehat{p}$ gives
\begin{equation}\label{eq:rot-multiplier}
 W=\frac{R k^2\mu}{\mu^3+\Omega^2\ell^2}\,T_{kj}.
\end{equation}
Because the sine basis is complete in $L^2(0,1)$,~\eqref{eq:rot-multiplier} is valid for IH3 as well as IH1. Maximizing $\mu/(\mu^3+\Omega^2\ell^2)$ over $\mu>0$ yields $(2^{2/3}/3)(\Omega\ell)^{-4/3}$. Since the summand is decreasing in the frequency variable, for distance $r=\min(z,1-z)$ from either plate we have
\[
 2\sum_{j\ge 1}\frac{\min\bigl((j\pi r)^2,1\bigr)}{(j\pi)^{8/3}}
 \le\frac{2}{\pi}\int_0^\infty\frac{\min\bigl((xr)^2,1\bigr)}{x^{8/3}}\,dx
 =\frac{36}{5\pi}\,r^{5/3}.
\]
Applying Cauchy--Schwarz in $j$ against $k T_{kj}$ and horizontal Parseval gives
\begin{equation}\label{eq:rot-lambda-vel}
 [\overline{|\Lambda^{-1}w|^2}(z)]_\tau^{1/2}
 \le A_*\,\rho\,\langle|\nabla_h T|^2\rangle_\tau^{1/2}\,r^{5/6}.
\end{equation}

For the full equations~\eqref{eq:boussinesq}, apply~\eqref{eq:shifted-energy} to the horizontal gradient $\Lambda G$ in the thin comparison layer $\D_\delta$, using $\int_{\D_\delta} wS=\int_{\D_\delta}(\Lambda^{-1}w)(\Lambda G)$. Integrating the square of~\eqref{eq:rot-lambda-vel} over $0<z<\delta$ and taking the square root yields $A_*\rho\sqrt{H_0}\sqrt{3/8}\,\delta^{4/3}$ in the limit; multiplying by $\delta^{3/2}/(2\sqrt{m})$ from~\eqref{eq:shifted-energy} and substituting into~\eqref{eq:layer-flux} proves~\eqref{eq:rot-bottom}. Applying~\eqref{eq:opt-delta} with $\beta+1$ replaced by $5/6$ and $c_\sigma L$ replaced by $K_m\rho:=(A_*\sqrt{3/8}/(4m))\rho$ gives the optimizer $\delta_*=\min\{1,(\rho/\rho_\sigma)^{-6/5}\}$, where $\rho_\sigma=\sigma/[2(\sigma+5/6)K_m]$. At $\delta_*=1$ ($\rho\le\rho_\sigma$), $\frac12-K_m\rho\ge\frac12-K_m\rho_\sigma=\frac{5}{2(6\sigma+5)}$; at $\delta_*<1$ ($\rho>\rho_\sigma$), $Y\ge\frac{5}{2(6\sigma+5)}(\rho/\rho_\sigma)^{-6\sigma/5}$, proving~\eqref{eq:rot-explicit}. In the weak energy framework of Section~\ref{sec:energy}, the extra approximation error in~\eqref{eq:rot-lambda-vel} for the smooth drifts $u_j$ tends to zero at each fixed choice of horizontal periods because $\Lambda^{-1}$ is bounded on horizontal mean-zero functions; no period-dependent factor survives the limit $j\to\infty$.

\subsection{The reduced NH-QG model and the common mean bound}\label{sec:rot-reduced}

The asymptotically reduced rapidly rotating stress-free non-hydrostatic quasigeostrophic (NH-QG) IH1 model of Zhang et al.~\cite{Zhang2026} tracks a horizontal mean temperature $M(z,t)$, zero-mean fluctuation $\theta$, streamfunction $\psi$, and vertical vorticity $\zeta$ in rescaled variables:
\begin{equation}\label{eq:nhqg}
\begin{aligned}
 \psi_z&=\rho\theta+\Delta_h w,\qquad -w_z=\Delta_h\zeta,\qquad \zeta=\Delta_h\psi,\\
 \theta_t+J(\psi,\theta)+w M_z&=\Delta_h\theta,\\
 \Ek^{-2/3} M_t+\partial_z\overline{w\theta}&=M_{zz}+1,
\end{aligned}
\end{equation}
where $J(\psi,\theta)=\psi_x\theta_y-\psi_y\theta_x$ and $w=\theta=M=\psi_z=\zeta_z=0$ on $z=0,1$. Consider global regular horizontally periodic solutions with zero horizontal means for the fluctuation fields, as in~\cite{Zhang2026}. Eliminating $\psi$ and $\zeta$ gives $W=\rho k^4\theta_{kj}/(k^6+\ell^2)$. Since $k^2/(k^6+\ell^2)\le(2^{2/3}/3)\ell^{-4/3}$, the estimate~\eqref{eq:rot-lambda-vel} holds verbatim with $\theta$ replacing $T$. Testing the two scalar equations in~\eqref{eq:nhqg} by $\theta$ and $M$ cancels the exchange term, giving
\[
 \frac12\frac{d}{dt}\bigl(\|\theta\|_2^2+\Ek^{-2/3}\|M\|_2^2\bigr)
 +\|\nabla_h\theta\|_2^2+\|M_z\|_2^2=\int_0^1 M\,dz.
\]
For fixed parameters and periods, horizontal Poincar\'e for $\theta$ and vertical Poincar\'e for $M$ bound this energy uniformly in time, so the time-averaged mean equation again yields a flux of slope one up to a vanishing primitive error. Here $\Theta_*=\liminf_{\tau\to\infty}[\int_0^1 M\,dz]_\tau$ and $H$ is the associated limit of $\langle|\nabla_h\theta|^2\rangle_\tau$.

For the full system~\eqref{eq:boussinesq}, set $M=\overline{T}$ and invoke~\eqref{eq:energy}. In both systems the averaged squared norm of $M_z$ is at most $\Theta-H$. Average the outward flux over two boundary layers of equal thickness $\delta\le 1/2$ adjacent to $z=0$ and $z=1$ and add them; the unknown additive flux constant cancels, leaving a limiting sum of $1-\delta$. Cauchy--Schwarz bounds the combined conductive part by $\sqrt{2(\Theta-H)/\delta}$. For the convective part on the union of both layers, horizontal dual pairing with~\eqref{eq:rot-lambda-vel} contributes $A_*\rho\sqrt{H}\sqrt{3/4}\,\delta^{4/3}$ multiplied by $\sqrt{H}/\delta$, yielding
\[
 1-\delta\le\sqrt{2(\Theta-H)/\delta}+C_*\rho\delta^{1/3} H.
\]
Setting $\gamma_0=C_*\rho\delta^{1/3}$ and applying $\sqrt{2x/\delta}\le \gamma_0 x+1/(2\gamma_0\delta)$ eliminates $H$ and gives
\[
 \Theta\ge\frac{1-\delta-1/(2C_*\rho\delta^{4/3})}{C_*\rho\delta^{1/3}}.
\]
Choosing $d_0=(5/(2C_*))^{3/4}$ and $\delta=d_0\rho^{-3/4}$ satisfies $\delta\le 1/2$ whenever $\rho\ge (2d_0)^{4/3}$, and produces~\eqref{eq:rot-mean} because $(2d_0)^{4/3}<9.081$, $4/(5C_* d_0^{1/3})>0.83697$, and $d_0^{2/3}/C_*<2.73646$. For $\rho\ge 19.18$, the margin over $0.6599\,\rho^{-3/4}-1.512\,\rho^{-3/2}$ is strictly positive because $0.17707\,(19.18)^{3/4}>1.22446$ (and likewise $0.17697\,(19.2)^{3/4}>1.22646$ against the three-significant-figure rounding $0.66\,\rho^{-3/4}-1.51\,\rho^{-3/2}$ at $\rho\ge 19.2$).

Notice that this proof of~\eqref{eq:rot-mean} assumes no sign for the plate fluxes of~\eqref{eq:nhqg}. Because the reduced system separates mean and fluctuation and does not carry the full scalar comparison principle used in~\eqref{eq:rot-bottom}, the bottom estimate~\eqref{eq:rot-bottom} is stated strictly for~\eqref{eq:boussinesq}.

\section{Mean temperature between stress-free plates}\label{sec:sf-mean}

\begin{theorem}[Stress-free bulk mean temperature]\label{thm:sf-mean}
Consider~\eqref{eq:boussinesq} with stress-free plates, either in two dimensions at any positive or infinite Prandtl number ($\Omega=0$) or in three dimensions at $\Prn=\infty$ with any vertical rotation $\Omega\ge 0$. Then $\Theta_*\ge c\,R^{-5/17}$ holds for each coefficient $c$ on the corresponding range of $R$ in Table~\ref{tab:sf-mean}.
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcc@{}}
\toprule
Rayleigh-number range & $c$ for IH1 & $c$ for IH3 \\
\midrule
$R\ge 10^5$ & $1.01508524$ & $1.59085172$ \\
$R\ge 10^6$ & $1.09770719$ & $1.64344999$ \\
$R\ge 10^7$ & $1.14056362$ & $1.66954074$ \\
$R\ge 10^8$ & $1.16254758$ & $1.68328332$ \\
All sufficiently large $R$ & $1.18556942$ & $1.69755807$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Certified prefactors $c$ in Theorem~\ref{thm:sf-mean} for $\Theta_*\ge c\,R^{-5/17}$.}
\label{tab:sf-mean}
\end{table}

In IH1, Theorem~\ref{thm:sf-mean} preserves the $-5/17$ exponent of Whitehead and Doering~\cite{WhiteheadDoering2012} while raising the asymptotic prefactor from $0.8473$ (2D) and $0.6910$ (3D, $\Prn=\infty$) to $1.18556942$ across both regimes, by combining both plate fluxes and retaining the dependence of kinetic dissipation on $Q$. In IH3, a single top layer suffices and improves the exponent from $-1/3$~\cite[Eq.~(2.50)]{Goluskin2016} to $-5/17$.

\subsection{Weighted wall measurements}\label{sec:weighted-wall}

Let $f\in L^2(0,1)$ be nonnegative with $\int_0^1 f(x)\,dx=1$, and define its moments
\[
 a_1=\int_0^1 x f(x)\,dx,\qquad
 a_2=\int_0^1 f(x)^2\,dx,\qquad
 a_3=\int_0^1\left(\int_x^1 y f(y)\,dy\right)^2 dx.
\]
Apply the normalized weight $f(r/\delta)/\delta$ on a boundary layer at distance $r\in(0,\delta)$ from a cold plate. By~\eqref{eq:flux}, in IH1 the limiting weighted top and bottom outward fluxes equal $\tfrac12+Q-\delta a_1$ and $\tfrac12-Q-\delta a_1$, respectively; in IH3 the limiting weighted top flux equals $1-\delta a_1$. Throughout this section we set $\Theta=\Theta_*$.

On each cold boundary layer, Cauchy--Schwarz bounds the conductive contribution in modulus by $\sqrt{a_2/\delta}$ times the space--time $L^2$ norm of $\partial_z\overline{T}$ over that layer. For the convective term, set $T^\circ=T-\overline{T}$, which vanishes on any cold plate and satisfies $\overline{wT}=\overline{wT^\circ}$. Writing $D(y)=[\overline{|\partial_y T^\circ|^2}(y)]_\tau^{1/2}$ in the distance coordinate $y$ from the plate, integrating from $y=0$, applying~\eqref{eq:sf-L}, exchanging the order of integration, and using Cauchy--Schwarz bounds the absolute weighted convection by
\[
 \frac{L_\tau}{\delta}\int_0^\delta r f(r/\delta)\left(\int_0^r D(y)\,dy\right)dr
 \le L_\tau\delta^{3/2}\sqrt{a_3}\left(\int_0^\delta D(y)^2\,dy\right)^{1/2}.
\]
Because $\partial_z\overline{T}$ and $\partial_z T^\circ$ are orthogonal in $L^2$, squaring the sum of the conductive and convective bounds via Cauchy--Schwarz in two components, summing over the disjoint boundary layers ($\delta\le 1/2$ in IH1; $\delta\le 1$ in IH3), and invoking~\eqref{eq:energy} yields
\begin{equation}\label{eq:weighted-master}
\begin{aligned}
 2(\tfrac12-\delta a_1)^2+2Q^2 &\le \Theta\bigl(a_2/\delta+a_3 L^2\delta^3\bigr)
 &&\text{in IH1},\quad 0<\delta\le\tfrac12,\\
 (1-\delta a_1)^2 &\le \Theta\bigl(a_2/\delta+a_3 L^2\delta^3\bigr)
 &&\text{in IH3},\quad 0<\delta\le 1.
\end{aligned}
\end{equation}
Since each layer flux is bounded in absolute value, no sign assumption on individual plate fluxes is required.

\subsection{Uniform scalar inequalities}\label{sec:scalar-certs}

By~\eqref{eq:sf-L} and~\eqref{eq:global-bounds}, $L^2$ in~\eqref{eq:weighted-master} satisfies $L^2\le R^{5/4}Q^{3/4}\Theta^{1/4}/(3\sqrt{3})$. For fixed $\delta>0$, the resulting right-hand side is strictly increasing in $\Theta$. Set
\[
 X=c\,R^{-5/17},\qquad \delta=h\,R^{-5/17},\qquad
 K=\frac{a_3 h^3 c^{5/4}}{3\sqrt{3}}.
\]
Evaluating the right-hand side at $\Theta=X$ cancels all powers of $R$ and gives $c a_2/h+K Q^{3/4}$. On $Q\in[0,1/2]$, the expression $2Q^2-K Q^{3/4}$ achieves its minimum at $Q_0=\min\{1/2,(3K/16)^{4/5}\}$; in IH3 we take $Q_0=1/2$. Therefore, to prove $\Theta_*\ge X$ it suffices to exhibit a weight $f$ and width parameter $h$ for which $\delta$ is admissible and the residual
\begin{equation}\label{eq:residual}
 \begin{cases}
  2(\tfrac12-\delta a_1)^2+2Q_0^2-c a_2/h-K Q_0^{3/4} & \text{in IH1},\\
  (1-\delta a_1)^2-c a_2/h-K Q_0^{3/4} & \text{in IH3},
 \end{cases}
\end{equation}
is strictly positive.

As $R$ increases, $\delta=h R^{-5/17}$ decreases and each residual in~\eqref{eq:residual} is nondecreasing, since $0\le a_1\le 1$ and the layer thicknesses are admissible (so $\tfrac12-\delta a_1\ge 0$ in IH1 and $1-\delta a_1\ge 0$ in IH3). Hence a strict certificate at a finite threshold $R_0$ holds automatically for all $R\ge R_0$. Moreover, a strictly positive residual in the $\delta=0$ limit of~\eqref{eq:residual} (formed after the powers of $R$ have canceled) certifies $\Theta_*\ge c R^{-5/17}$ for all sufficiently large $R$ by continuity.

We construct $f=g^2/\int_0^1 g^2$ from degree-7 Chebyshev polynomials $g(x)=\sum_{j=0}^7 b_j \mathcal{T}_j(2x-1)$ with integer coefficients $b_j$ (Figure~\ref{fig:chebyshev}). For instance, the limiting IH1 witness uses $h=4.285711449$ and
\[
 (b_0,\dots,b_7)=(100000000,-90002275,-20237522,1527618,1968179,3136330,2401533,1242927),
\]
while the limiting IH3 witness uses $h=5.302964003$ and
\begin{multline*}
 (b_0,\dots,b_7)=(100000000,-135228837,20377821,26353793,\\
 -6747472,-7677027,-637394,3585970).
\end{multline*}
All ten integer-coefficient witnesses are stored in \texttt{weights.json} inside the supplementary archive (Appendix~\ref{app:verification}). Exact rational integration of $g^2$ followed by 192-bit Arb interval evaluation of~\eqref{eq:residual} gives strictly positive residuals exceeding $4.6\times 10^{-7}$ in IH1 and $6.2\times 10^{-7}$ in IH3, proving Theorem~\ref{thm:sf-mean}. Numerical optimization is used solely to discover feasible candidates and plays no part in the proof.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  width=11.4cm, height=5.5cm,
  xmin=0, xmax=1.0,
  ymin=0, ymax=3.45,
  xlabel={Scaled distance from cold plate $x = r/\delta \in [0,1]$},
  ylabel={Normalized weight $f(x)$},
  grid=major,
  grid style={black!10},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  legend style={
    at={(0.98,0.96)}, anchor=north east,
    font=\scriptsize, fill=white, fill opacity=0.95,
    draw=black!35, inner sep=3pt, cells={anchor=west}
  }
]
  \addplot[dashed, black!60, line width=0.95pt, domain=0:1, samples=2] {1};
  \addlegendentry{Uniform weight $f \equiv 1$}

  \addplot[solid, green!38!black, line width=1.45pt, mark=*, mark repeat=4, mark size=1.8pt]
    coordinates {
      (0.000,1.9773) (0.025,1.9938) (0.050,1.9889) (0.075,1.9704) (0.100,1.9437)
      (0.125,1.9117) (0.150,1.8760) (0.175,1.8370) (0.200,1.7946) (0.225,1.7483)
      (0.250,1.6976) (0.275,1.6423) (0.300,1.5822) (0.325,1.5176) (0.350,1.4491)
      (0.375,1.3773) (0.400,1.3032) (0.425,1.2279) (0.450,1.1521) (0.475,1.0769)
      (0.500,1.0028) (0.525,0.9303) (0.550,0.8596) (0.575,0.7904) (0.600,0.7224)
      (0.625,0.6553) (0.650,0.5882) (0.675,0.5208) (0.700,0.4528) (0.725,0.3841)
      (0.750,0.3155) (0.775,0.2482) (0.800,0.1843) (0.825,0.1264) (0.850,0.0775)
      (0.875,0.0401) (0.900,0.0156) (0.925,0.0034) (0.950,0.0001) (0.975,0.0003)
      (1.000,0.0000)
    };
  \addlegendentry{IH1 limiting witness ($h=4.29,\ c=1.1855$)}

  \addplot[dash dot, blue!65!black, line width=1.35pt, mark=square, mark repeat=4, mark size=1.9pt, mark options={solid, fill=white}]
    coordinates {
      (0.000,3.0229) (0.025,3.1281) (0.050,3.1189) (0.075,3.0416) (0.100,2.9289)
      (0.125,2.8010) (0.150,2.6681) (0.175,2.5337) (0.200,2.3971) (0.225,2.2554)
      (0.250,2.1051) (0.275,1.9432) (0.300,1.7685) (0.325,1.5815) (0.350,1.3849)
      (0.375,1.1834) (0.400,0.9829) (0.425,0.7902) (0.450,0.6119) (0.475,0.4538)
      (0.500,0.3199) (0.525,0.2123) (0.550,0.1309) (0.575,0.0734) (0.600,0.0363)
      (0.625,0.0149) (0.650,0.0044) (0.675,0.0006) (0.700,0.0000) (0.725,0.0004)
      (0.750,0.0007) (0.775,0.0006) (0.800,0.0003) (0.825,0.0000) (0.850,0.0000)
      (0.875,0.0001) (0.900,0.0001) (0.925,0.0000) (0.950,0.0000) (0.975,0.0000)
      (1.000,0.0000)
    };
  \addlegendentry{IH3 limiting witness ($h=5.30,\ c=1.6975$)}

  \node[anchor=east, font=\tiny, align=left, fill=white, fill opacity=0.95, text opacity=1, inner sep=2.5pt, draw=black!25]
    at (axis cs:0.985, 1.66) {Wall concentration cuts convective\\[-1pt]moment $a_3$ while bounding $a_2 = \int_0^1 f^2$};
\end{axis}
\end{tikzpicture}
\caption{Certified limiting degree-7 Chebyshev wall weight profiles $f(x)=g(x)^2/\int_0^1 g^2$ for Theorem~\ref{thm:sf-mean} (IH1 and IH3) compared against the uniform weight $f\equiv 1$.}
\label{fig:chebyshev}
\end{figure}

\section{Quantitative comparison with an earlier guarantee}\label{sec:comparison}

For nonrotating infinite-Prandtl IH1 at fixed horizontal periods, Theorems~2.1 and~2.3 and Corollary~2.4 of the unrefereed October 2026 preprint~\cite{AnonZenodo2026} establish the explicit bound
\begin{equation}\label{eq:zenodo-func}
 B\ge\mathcal{B}[\mu_0],\qquad
 \mathcal{B}[\mu_0]=\frac{\int_0^1 z\exp\bigl(-\int_0^z \mu_0(y)\,dy\bigr)\,dz}{\int_0^1 \exp\bigl(-\int_0^z \mu_0(y)\,dy\bigr)\,dz},\qquad
 \mu_0=\tfrac12 R\,\mathcal{T}_{\max}\,\Phi.
\end{equation}
Here $\Phi(z)$ is the integral over source height and the full horizontal plane of the absolute unit-$R$ vertical Stokes kernel, and the stated ceiling $\mathcal{T}_{\max}=1+\frac{e}{2\pi^2}\max\{2,\log(2^{n+1}|\widetilde{\D}|)\}$---where $|\widetilde{\D}|$ denotes the volume of the enlarged periodic cell of that theorem---satisfies $\mathcal{T}_{\max}\ge 1+e/\pi^2>1$. We compare our bounds directly against this explicit expression; formulas using a separately measured, solution-dependent maximum temperature are a different comparison.

The functional $\mathcal{B}[\mu_0]$ decreases under any pointwise increase of $\mu_0$: the ratio $q_0(z)$ of the new to old unnormalized densities is nonincreasing in $z$, so its covariance with $z$ under the old probability measure is nonpositive (as seen by integrating $(z-z')(q_0(z)-q_0(z'))\le 0$ over two independent points). Consequently, replacing $\mathcal{T}_{\max}$ by $1$ and $\Phi$ by any pointwise lower bound yields a rigorous \emph{upper enclosure of the earlier bound} $\mathcal{B}[\mu_0]$ (not an upper bound on the actual bottom heat loss $B$).

To lower-bound $\Phi(z)$, probe the full-space horizontal Stokes kernel with $\cos(kx)\varphi(z)$ of modulus at most $1$ (independent of $y$ in 3D); such plane waves are admissible probes regardless of the physical periods and need not be physical temperatures. Set $p_0(z)=z(1-z)$.
\begin{itemize}
\item \emph{Stress-free plates:} take $k=\pi$ and $\varphi(z)=\sin(\pi z)$. By~\eqref{eq:rot-multiplier} at $\Omega=0$, the vertical velocity amplitude is $\sin(\pi z)/(4\pi^2)$. Since $\sin(\pi z)\ge 2z\ge 2p_0(z)$ on $[0,1/2]$ by concavity, reflection and $2/(4\pi^2)>1/20$ give $\Phi(z)\ge p_0(z)/20$.
\item \emph{No-slip plates:} take $k=4$ and response $v=p_0^2-p_0^3/2$. The clamped equation~\eqref{eq:stokes-ode} at unit $R$ requires forcing $(\partial_{zz}-16)^2 v/16=-\tfrac14+\tfrac{75}{4}p_0-14p_0^2-8p_0^3$, which increases monotonically in $p_0\in[0,1/4]$ from $-1/4$ to $55/16$. Dividing both forcing and response by $55/16$ gives $\Phi(z)\ge (14/55)p_0^2\ge p_0^2/4$.
\end{itemize}
For either polynomial lower bound, the primitive $\int_0^z \mu_0(y)\,dy$ is explicit. Partitioning $[0,1]$ at $(j/4096)^2$ ($0\le j\le 4096$), evaluating the decreasing density at the right endpoint for a denominator lower bound and at the left endpoint times the exact integral of $z$ for a numerator upper bound, and executing the sum in 192-bit Arb arithmetic produces Table~\ref{tab:zenodo-compare} and Figure~\ref{fig:quantitative}(b).

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rcccc@{}}
\toprule
$R$ & Stress-free~\eqref{eq:master-layer} (lower) & Stress-free~\eqref{eq:zenodo-func} (upper) & No-slip~\eqref{eq:master-layer} (lower) & No-slip~\eqref{eq:zenodo-func} (upper) \\
\midrule
$10^5$ & $0.055636$ & $0.016265$ & $0.049417$ & $0.032801$ \\
$10^6$ & $0.027093$ & $0.005108$ & $0.025247$ & $0.014909$ \\
$10^7$ & $0.013193$ & $0.001620$ & $0.012898$ & $0.006867$ \\
$10^8$ & $0.006424$ & $0.000517$ & $0.006589$ & $0.003183$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Exact optimized thin-layer lower bounds~\eqref{eq:master-layer} (conservatively rounded down) versus rigorous upper enclosures of the earlier fixed-period bound~\eqref{eq:zenodo-func} (conservatively rounded up; not upper bounds on actual $B$). The no-slip column evaluates the $\beta=2$ bound; for $R\lesssim 7.8\times 10^7$ the $\beta=3/2$ bound is slightly larger (e.g., $0.05223$ versus $0.04942$ at $R=10^5$), and taking the maximum further strengthens the finite-$R$ floor.}
\label{tab:zenodo-compare}
\end{table}

\section{Discussion}\label{sec:discussion}

Two local mechanisms govern the guaranteed bottom response in internally heated convection. Uniform volumetric heating supplies an amount proportional to the thickness of a bottom layer, while the advective penalty depends on how rapidly the root-mean-square vertical velocity can grow away from the floor. Integrating the flux balance across the thin layer yields a temperature difference directly in IH3, whereas in IH1 one must divide by the layer thickness to recover a wall flux; this accounts for the exact factor of two between the IH1 and IH3 exponents in Theorem~\ref{thm:bottom}. Notably, the concave-function proof and the thin-layer comparison proof yield identical scaling exponents despite using quite different information about the temperature field, with the comparison proof achieving sharper prefactors through the exact Green operator on $(0,\delta)$. Neither argument indicates that physical flows saturate these bounds, leaving three concrete analytical questions that delineate where the present methods stop.

\openquestion{Open Question 8.1. How small can the bottom fraction be?}
For each class in Theorem~\ref{thm:bottom}, what is the infimum of $\gamma\ge 0$ for which $B\ge c\,R^{-\gamma}$ holds uniformly at large $R$ over all admissible trajectories and horizontal periods, with $c>0$ independent of $R$? The universal and rigid nonrotating infinite-Prandtl estimates establish upper bounds $1/3$ and $7/24$ on the respective infima. By contrast, Arslan and Rojas~\cite{ArslanRojas2025} report a no-slip slope near $-0.092$ over a finite range of two-dimensional simulations at $\Prn=10^3$. An extremal flow construction would clarify whether the gap reflects slack in the wall-velocity inequalities or limitations of the sampled flows; a simulation slope at finite Prandtl number supplies no rigorous endpoint for the infinite-Prandtl problem.

\openquestion{Open Question 8.2. Can a fourth moment improve the bulk temperature exponent?}
For nonrotating stress-free IH1 in the regimes of Theorem~\ref{thm:sf-mean}, let $E_\xi$ denote the limiting averaged squared horizontal vorticity and $F_\xi$ the limiting average of $(\xi\cdot\partial_z\xi)^2$ along the same sequence (taking limit superiors if needed). Can one prove
\[
 \langle T^2|\xi|^2\rangle\le C\,E_\xi\Theta^\alpha\qquad\text{for some }\alpha>8/5
\]
with a constant $C$ uniform in $R$ and the horizontal periods, or obtain the corresponding fourth-order dissipation estimate by another method?

To see why $\alpha=8/5$ is the threshold, testing the vorticity equation (or the horizontal curl of the Stokes equation at $\Prn=\infty$) by $|\xi|^2\xi$ as in Ding et al.~\cite{Ding2026} gives $F_\xi\le\frac{n+1}{12}R^2\langle T^2|\xi|^2\rangle$ on regular trajectories, while their weighted trace estimate gives $L^2\lesssim (E_\xi F_\xi)^{1/3}$. Combining the proposed fourth-moment bound with $E_\xi\le R/2$ would give $L^2\lesssim R^{4/3}\Theta^{\alpha/3}$. Taking $f\equiv 1$ and $\delta$ a sufficiently large fixed multiple of $\Theta$ in~\eqref{eq:weighted-master} when $\Theta$ is small would then absorb the conductive term and yield $\Theta\gtrsim R^{-4/(12+\alpha)}$, strictly beating $-5/17$ whenever $\alpha>8/5$. Because uniform heating prevents a boundary-temperature maximum principle of Rayleigh--B\'enard type, even an $O(1)$ pointwise ceiling on $T$ would yield only $\alpha=0$ by this route.

\openquestion{Open Question 8.3. Does finite-Prandtl vortex stretching change the stress-free bound?}
In three-dimensional stress-free convection at fixed finite $\Prn$ and $\Omega=0$, does a bound $B\ge c(\Prn)R^{-5/16}$ hold uniformly in the horizontal periods for all sufficiently large $R$? Unlike the planar enstrophy balance of Section~\ref{sec:planar-enstrophy}, three-dimensional vorticity evolution includes the vortex-stretching term. A positive answer would show that the gain over the universal energy exponent $-1/3$ survives vortex stretching, perhaps by controlling only the horizontal vorticity components entering Lemma~\ref{lem:sf-trace}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Computational verification of numerical constants}\label{app:verification}

All reductions from the Boussinesq equations~\eqref{eq:boussinesq} and reduced model~\eqref{eq:nhqg} to the scalar inequalities~\eqref{eq:master-layer}, \eqref{eq:rot-mean}, \eqref{eq:residual}, and~\eqref{eq:zenodo-func} are purely analytical. The numerical constants in Theorem~\ref{thm:bottom} (Table~\ref{tab:thm1-bounds}), the rotating mean-temperature bound~\eqref{eq:rot-mean} of Theorem~\ref{thm:rotating}, Theorem~\ref{thm:sf-mean} (Table~\ref{tab:sf-mean}), and Table~\ref{tab:zenodo-compare} are certified via exact rational polynomial arithmetic and 192-bit Arb ball enclosures (\texttt{python-flint==0.9.0}) by the supplementary archive \texttt{heat-bounds-replay-v1.tar.gz} accompanying this article, which has SHA-256 digest
\[
 \texttt{fa1ee167114b57ca51f1def414f4e8fb2e0bfd402e8c697c6fc85d8f9b945e29}.
\]
Table~\ref{tab:archive-manifest} maps the authoritative verification files to the results checked.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{0.52\textwidth} l@{}}
\toprule
File in \texttt{heat-bounds/} & Mathematical claims verified & SHA-256 prefix \\
\midrule
\texttt{replay.py} & End-to-end driver and manifest verification (\texttt{SHA256SUMS}) & \texttt{64ee7436ac27d3bf} \\
\texttt{check.py} & Theorem~\ref{thm:rotating} constants~\eqref{eq:rot-mean}, Theorem~\ref{thm:sf-mean} residuals~\eqref{eq:residual}, Table~\ref{tab:zenodo-compare} enclosures, 30 negative controls & \texttt{fe54c9d8f2934905} \\
\texttt{audit.py} & Clamped trace polynomials, Green integrals, Theorem~\ref{thm:bottom} prefactors~\eqref{eq:master-layer} & \texttt{6dd47e904bcde0fb} \\
\texttt{weights.json} & All 10 integer-coefficient degree-7 Chebyshev witnesses (\texttt{R=0} codes the limit) & \texttt{2d80a468b9688f00} \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Core verification files in \texttt{heat-bounds-replay-v1.tar.gz} (full 64-hex digests in \texttt{SHA256SUMS}).}
\label{tab:archive-manifest}
\end{table}

After unpacking the archive in a Python environment with \texttt{python-flint==0.9.0}, running \texttt{python3 heat-bounds/replay.py} completes in roughly $5$ seconds on a single CPU core, verifying all SHA-256 digests, rational identities, the Theorem~\ref{thm:bottom},~\eqref{eq:rot-mean}, and Theorem~\ref{thm:sf-mean} prefactors and width conditions, Table~\ref{tab:zenodo-compare} enclosures, and 30 tampered negative controls (zero polynomial, oversized layer, and inflated prefactor for each witness); the rotating-bottom constants in~\eqref{eq:rot-explicit} and the intermediate-branch crossover near $\rho\approx 14.32$ are elementary closed-form evaluations from~\eqref{eq:rot-consts}. Running \texttt{python3 heat-bounds/replay.py {-}{-}integrity-only} checks the file manifest using only the Python standard library. The archive also includes an optional floating-point search script \texttt{search.py} used solely to locate feasible candidate witnesses and never invoked during verification.

\end{document}